\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
  urlcolor=purple,filecolor=purple]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\CC}{\mathcal C}
\newcommand{\KK}{\mathcal K}
\newcommand{\DD}{\mathcal D}

\newcommand{\LL}{\mathcal L}

\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\avg}[1]{\langle #1\rangle}
\newcommand{\surv}{\overline\Phi}
\newcommand{\NN}{\mathcal N}
\newcommand{\HH}{\mathcal H}
\newcommand{\WW}{\mathcal W}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\allowdisplaybreaks
\hypersetup{pdftitle={Exact Collision Energy and Increment Asymptotics for the Ternary Syracuse Law},
  pdfauthor={Yakun Wang},
  pdfkeywords={Collatz map, Syracuse random variable, collision energy,
  primitive Fourier energy, total variation, Gaussian approximation}}
\title{\Large\bfseries\MakeUppercase{Exact Collision Energy and Increment}\\
  \MakeUppercase{Asymptotics for the Ternary Syracuse Law}}
\author{Yakun Wang\\[-2pt]\small\href{mailto:yakunw19@gmail.com}{\texttt{yakunw19@gmail.com}}}
\date{\small 30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Motivated by the constructions of the hyperreal and surreal numbers,
we ask how much of an integer's arithmetic history a ternary
residue retains. Form two lists by drawing all gaps independently,
with probability $2^{-e}$ for a gap of size $e\ge1$.
Conditioning on agreement of the Syracuse offsets modulo $3^n$
gives the collision law of the common residue. Requiring the
first $n$ gaps to agree term by term gives a second law, with
gap probabilities $3\cdot4^{-e}$. The two laws agree on the
lowest digit. On all $n$ digits their total variation distance
tends to one.

Let $\rho_n$ be the offset density at depth $n$ relative to Haar
probability and $\CC_n=\int\rho_n^2$. By tracking the squares
of the signed increments $W_j=\rho_{j+1}-\rho_j$, we recover
$\CC_n=\DD n+\DD_0+O_A(n^{-A})$ and
$\CC_{n+1}-\CC_n=\DD+O_A(n^{-A})$ for every $A>0$.
We obtain a two-term expansion in $L^1$ for the projection of
$\rho_n^2$ onto the lowest $m$ digits. At this resolution the
total variation distance $V_{n,m}$ between the two laws satisfies
\[
 m-nV_{n,m}\asymp\log m
 \qquad(m\longrightarrow\infty,\ n\ge m).
\]
We determine the dependence of this correction on $n$ up to every
inverse power of $\log m$. At the entropy threshold we sharpen
the upper bound by a term of order $\log\log m$.

Under the collision law, $\log\rho_n/n$ tends in distribution to
the uniform law on $[0,\mu]$, where $\mu=\log3-\tfrac43\log2$.
A two-term Gaussian expansion at the upper endpoint gives the
Kolmogorov distance to this uniform law as
\[
 \frac{2\log 2}{3\mu\sqrt{2\pi n}}
 +\frac{\DD_0-\gamma}{2\DD n}+o(n^{-1}),
\]
where $\gamma$ is the finite part of the second moment of the
limiting density under a hard cutoff.

With weight proportional to $W_{m+d}^2$, the centered and scaled
$\log\rho_m$ has Kolmogorov distance $\KK_d/\sqrt m+O(m^{-1})$
from the standard normal law, uniformly in $d\ge0$. Finite formulas
approximate both one-sided coefficients to every inverse power
of the depth. We give a sufficient condition for the excess
in the upper tail to dominate the shortfall.

Lean~4 proofs cover all 22 numbered results, using Morris's
formalization of Tao's fine-scale mixing theorem. One numerical
lower bound also uses an external result on absolute continuity.%
\footnote{See \texttt{collision-energy} in \url{https://github.com/wyakun/collatz-papers}.}

\medskip
\noindent\textit{2020 Mathematics Subject Classification.}
Primary 11B37. Secondary 11K55, 60F05, 60G42.\\
\textit{Keywords.} Collatz map, Syracuse random variable, collision
energy, primitive Fourier energy, total variation, Gaussian approximation.
\end{abstract}

\section{What is visible at a collision?}\label{sec:intro}

We study the comparison in Avitia's collision experiment
\cite[Section~1.1]{avitia}. Consider two independent lists of
positive integers, each recording how many divisions by two
occur between successive odd steps. Suppose the two affine
offsets agree modulo $3^n$. Squaring the probability
of each \emph{individual list} and normalizing gives a simple law
for a shared list. Squaring the probability of each \emph{residue}
also counts distinct lists with the same offset. At depth one the
two procedures give the same residue law. At depth $n$ their total
variation distance tends to one. We quantify the difference at
every intermediate resolution.

In the inverse-history problem of \cite{histories}, we compare
paths to the same integer. Redistributing divisions by two can
change the affine intercept while preserving the endpoint.
The largest intercept selects a winning history. Here the endpoint
information is a congruence. Every pair of histories with the same
residue contributes to the energy, with its probability weight.
We use ordinary real and $3$-adic analysis throughout.

\subsection{The law and its energy}

Let $e_1,e_2,\ldots$ be independent, with
$\PP(e_i=e)=2^{-e}$ for $e\ge1$. Set $s_j=e_1+\cdots+e_j$ and
\begin{equation}\label{eq:law}
 Y=\sum_{j\ge1}3^{j-1}2^{-s_j}\in\Z_3,\qquad
 \rho_n(x)=3^n\PP(Y\equiv x\bmod 3^n),\qquad \rho_0=1 .
\end{equation}
The first $n$ summands suffice modulo $3^n$. Their sum is the
intercept of the composition of the maps $z\mapsto(3z+1)/2^{e_j}$
in order from the outside in.
Reversing an independent list gives the order used for the
Syracuse offset in \cite{tao}. No assertion about independent
gaps on an individual integer orbit is needed.

We write $\lambda$ for Haar probability on \emph{all} of $\Z_3$,
$\avg f=\int f\,d\lambda$, and $E_m$ for averaging on residue
classes modulo $3^m$. A function constant on these classes is
called a row of level $m$. Its integral is the arithmetic mean
of its $3^m$ entries. Define
\begin{equation}\label{eq:energy}
 \CC_n=\avg{\rho_n^2},\qquad
 \Delta_n=\CC_{n+1}-\CC_n,\qquad W_n=\rho_{n+1}-\rho_n .
\end{equation}
The collision probability is $3^{-n}\CC_n$. The law of the common
residue has density $\rho_n^2/\CC_n$. We call it the collision law
and denote it by $\PP_n$.

All logarithms are natural. Write
\[
 a=\log2,\qquad b=\log(3/2),\qquad
 \mu=b-a/3>0,\qquad \sigma=2a/3 .
\]
We call an error \emph{rapid} in $n$ if it is $O_A((n+1)^{-A})$
for every $A>0$. Constants in uniform estimates are independent of
all the displayed depths. All depths are nonnegative integers unless
a positive depth is specified.

\begin{theorem}[Energy and increments]\label{thm:energy}
The law of $Y$ has a density $\rho$. The rows $\rho_n=E_n\rho$
converge to $\rho$ almost everywhere and rapidly in $L^1$.
For some $\DD>0$ and every $A>0$,
\begin{align}
 \Delta_n&=\avg{W_n^2}=\DD+O_A((n+1)^{-A}),\label{eq:inc}\\
 \CC_n&=\DD n+\DD_0+O_A((n+1)^{-A}),\qquad
 \DD_0=1+\sum_{j\ge0}(\Delta_j-\DD).\label{eq:scalar}
\end{align}
The series is absolutely convergent. The constants satisfy
\begin{equation}\label{eq:D}
 \DD=\frac23\int\rho(x)\rho(3x+1)\,d\lambda(x)
     =2\mu\kappa,\qquad
 \kappa=\lim_{t\to\infty}t^2\lambda\{\rho>t\}.
\end{equation}
Both limits
\begin{equation}\label{eq:parts}
 \Gamma=\lim_{t\to\infty}\big(\avg{\min(\rho^2,t^2)}-2\kappa\log t\big),
 \qquad
 \gamma=\lim_{t\to\infty}
 \left(\int_{\rho\le t}\rho^2\,d\lambda-2\kappa\log t\right)
\end{equation}
exist and $\gamma=\Gamma-\kappa$.
\end{theorem}

The Fourier transform of the probability masses at depth $n+1$
has squared norm $\CC_{n+1}$ for counting measure on the dual.
The primitive frequencies alone contribute $\Delta_n$. In
particular there is no shift of one in the constant $\DD_0$ when
the trivial character is included in $\CC_n$.

\subsection{The spatial distribution of the increments}

For $e\ge1$ let $T_e$ send a density to its image under
$z\mapsto(3z+1)/2^e$. Thus
\[
 T_e f(x)=3\one_{2^e x\equiv1\bmod3}
        f\big((2^e x-1)/3\big),
 \qquad
 L=\sum_{e\ge1}2^{-e}T_e,\quad
 P=\sum_{e\ge1}3\cdot4^{-e}T_e .
\]
The value of $T_e f$ off the indicated class is zero.
The two laws of interest have rows $\rho_n=L^n1$ and
$r_n=P^n1$. We call $r_n$ the tilted density. The tilted gap
law is the normalized square of the original one. Under it,
$\log3-e\log2$ has mean $\mu$ and variance $\sigma^2$.

\begin{theorem}[Local energy]\label{thm:local}
For all $d,m\ge0$, uniformly in $m$,
\begin{align}
 \norm{W_{d+m}^2-P^m W_d^2}_1
 +\norm{E_m W_{d+m}^2-\DD r_m}_1
 &\ll_A(d+1)^{-A},\label{eq:transport}\\
 \norm{E_m\rho_{m+d}^2-d\DD r_m-B_m}_1
 &\ll_A(d+1)^{-A}.\label{eq:local}
\end{align}
Here
\begin{equation}\label{eq:B}
 B_m=\rho_m^2+\sum_{j\ge0}\big(E_m W_{m+j}^2-\DD r_m\big).
\end{equation}
The sum of the $L^1$ norms of the summands is bounded independently
of $m$, and $\avg{B_m}=\DD m+\DD_0$.
\end{theorem}

In particular $B_0=\DD_0$. A projection of a squared difference
has a simple limiting shape even though the corresponding signed
difference projects to zero.

\subsection{The cost of discarding the higher digits}

For $0\le m\le n$ put
\begin{equation}\label{eq:V}
 V_{n,m}=\frac12\norm{\frac{E_m\rho_n^2}{\CC_n}-r_m}_1 .
\end{equation}
This is the total variation distance between the two probability
laws observed modulo $3^m$. At $m=n=1$, in residue order $0,1,2$,
the two densities agree since
\[
 \rho_1=(0,1,2),\qquad \CC_1=5/3,\qquad
 r_1=(0,3/5,12/5)=\rho_1^2/\CC_1 .
\]
In fact $V_{n,1}=0$ for every $n\ge1$, as observed in
\cite[end of Section~4]{avitia}. By \eqref{eq:square} below
$\rho_n^2=P f$ for a row $f$ with $\avg f=\CC_n$, so
\eqref{eq:project} gives $E_1\rho_n^2=\CC_n r_1$.

At $m=n=2$ the distinction is visible. In residue
order the ordinary and tilted rows are
\[
 7\rho_2=(0,8,16,0,11,4,0,2,22),\quad
 455r_2=(0,192,768,0,615,48,0,12,2460),
\]
so that $\CC_2=15/7$ and $V_{2,2}=272/2457$. These rows can
be computed from \eqref{eq:step} below.
For general $m$ we use the common mass at a variable multiplier $H$,
\[
 S_m(H)=\avg{\min(\rho_m^2,Hr_m)},\qquad
 S(H)=\sup_{m\ge0} S_m(H)\qquad(H\ge0).
\]

\begin{theorem}[Projected collision law]\label{thm:tv}
For fixed $H\ge0$, $S_m(H)$ is nondecreasing in $m$ and
converges to $S(H)$. There is a
$c\in(0,1)$ such that
\begin{equation}\label{eq:stable}
 0\le S(H)-S_m(H)\ll \sqrt H\,c^m
 \qquad(H\ge0,\ m\ge0).
\end{equation}
As $m\to\infty$, uniformly for all $n\ge m$ and each $A>0$,
\begin{align}
 \CC_n V_{n,m}
   &=\CC_m-S(\CC_m)+O_A((\log m)^{-A}),\label{eq:precise}\\
 \DD(m-nV_{n,m})
   &=S(\CC_m)-\DD_0(1-m/n)+O_A((\log m)^{-A}).\label{eq:projected}
\end{align}
In particular $m-nV_{n,m}\asymp\log m$. More precisely, let
$U>4/3$, $R>1$ and $1/2\le s\le1$ satisfy
\begin{equation}\label{eq:bases}
 R^s q(s)<1,\qquad q(s)=\frac{3^{2s-1}}{4^s-1}.
\end{equation}
For a constant $K$ depending on these parameters,
\begin{align}
 \frac{\DD\log H}{\log U}-K\le S(H)
 &\le \frac{\DD\log H}{\log R}+K \qquad (H\ \text{large}),\label{eq:logH}\\
 \frac{\log m}{\log U}-K\le m-nV_{n,m}
 &\le \frac{\log m}{\log R}+K\qquad(n\ge m,\ m\ \text{large}).
 \label{eq:logm}
\end{align}
\end{theorem}

At full resolution, $1-V_{m,m}=S_m(\CC_m)/\CC_m$. Thus the
overlap that remains at full resolution determines the correction
at all larger depths. For example, if $m$ tends to infinity along
any sequence with $n\ge m$, every limit point of
$(m-nV_{n,m})/\log m$ lies between
\[
 \frac{1}{\log(4/3)}
 \quad\text{and}\quad
 \frac{s}{-\log q(s)}\qquad(1/2\le s\le1,\ q(s)<1).
\]
For instance $s=21/31$, $R=108197/100000$ give an upper
bound below $12.70$, while the lower bound is about $3.4761$.
One can check \eqref{eq:bases} by raising the inequalities
$(9R)^s/3<1.557684<4^s-1$ to integer powers after rearranging.
Also $\log R\ge2(R-1)/(R+1)>10/127$.
Proposition~\ref{prop:entropy} relates this interval to the entropy
of a geometric gap law. It yields the upper bound
$12.692715$.
The absolute continuity result in \cite[Theorem~2(2)]{mahler}
gives a lower bound of $6.03949$.
Theorem~\ref{thm:front} improves the critical upper bound for
$m-nV_{n,m}$ by a positive multiple of $\log\log m$. Whether
there is a single limiting coefficient remains open here. For fixed $m$, \eqref{eq:local} gives
\begin{equation}\label{eq:fixedm}
 \CC_n V_{n,m}
 =\tfrac12\norm{B_m-\avg{B_m}r_m}_1
     +O_A((1+n-m)^{-A}) .
\end{equation}
In fact the error here is uniform in $m$ as well.

\subsection{The upper end of the logarithmic distribution}

Define
\[
 \phi(y)=\frac{e^{-y^2/2}}{\sqrt{2\pi}},\quad
 \surv(y)=\int_y^\infty\phi(v)\,dv,\quad
 \psi(y)=\phi(y)-y\surv(y)=\int_y^\infty(v-y)\phi(v)\,dv .
\]
For $n\ge1$, $x\in\R$ and $\beta\in\R$ put
\begin{align}
 y&=\frac{x-\mu n}{\sigma\sqrt n},\qquad
 \alpha=\DD/\mu=2\kappa,\qquad A_*=\alpha\sigma,\label{eq:y}\\
 \NN_n(x;\beta)&=A_*\sqrt n\,\psi(y)+\beta\surv(y)
                 -\frac{5A_*}{12}y\phi(y).\label{eq:profile}
\end{align}
Two different cuts of the energy are relevant. The excess above
$e^{2x}$ and the entire energy on the strict upper set are
\[
 T_n(x)=\avg{\pos{\rho_n^2-e^{2x}}},\qquad
 A_n(x)=\int_{\rho_n>e^x}\rho_n^2\,d\lambda .
\]

\begin{theorem}[Upper endpoint and Kolmogorov distance]\label{thm:edge}
Jointly as $n\to\infty$ and $x\to\infty$,
\begin{align}
 T_n(x)&=\NN_n(x;\DD_0-\Gamma)+o(1),\label{eq:excess}\\
 e^{2x}\lambda\{\rho_n>e^x\}&=\kappa\surv(y)+o(1),\label{eq:moving}\\
 A_n(x)&=\NN_n(x;\DD_0-\gamma)+o(1).\label{eq:above}
\end{align}
The errors tend to zero uniformly for $n\ge N$ and $x\ge X$
as $\min(N,X)\to\infty$. Under $\PP_n$ let $Z_n=\log\rho_n/n$,
with any value assigned on the zero cells. Write $d_n$ for the
Kolmogorov distance of its law from the uniform law on $[0,\mu]$.
Then
\begin{equation}\label{eq:kol}
 d_n=\frac{\sigma}{\mu\sqrt{2\pi n}}
      +\frac{\DD_0-\gamma}{2\DD n}+o(n^{-1}).
\end{equation}
\end{theorem}

The uniformity covers $x=\mu n+O(\sqrt n)$ as well as sequences
that leave this range in either direction. The error in
\eqref{eq:above} is additive before division by $\CC_n$.
The distinction between the two cuts matters even at $x=\mu n$,
where their difference tends to $\kappa/2$.

\subsection{The height seen by one increment}

How high is the density at a cell selected by a single
increment of the energy? For $d\ge0$ and for the
limiting case $d=\infty$, use the probability densities
\begin{equation}\label{eq:weights}
 p_{m,d}=\frac{E_m W_{m+d}^2}{\Delta_{m+d}},\qquad
 p_{m,\infty}=r_m .
\end{equation}
Every $\Delta_j$ is positive, as will also follow from
Lemma~\ref{lem:squares}. Write $\EE_{m,d}$ for expectation with
this density and set
\[
 X_m=\frac{\log\rho_m-\mu m}{\sigma},\qquad
 \delta_{m,d}=\sup_{x\in\R}\left|
  \int_{\rho_m>e^x} p_{m,d}\,d\lambda-
  \surv\left(\frac{x-\mu m}{\sigma\sqrt m}\right)\right|
 \quad(m\ge1).
\]
Zero cells have zero mass under \eqref{eq:weights}. In particular
$\delta_{m,d}$ is the Kolmogorov distance from $X_m/\sqrt m$
to a standard normal variable.

For a sharp constant we need the position of the cut within a
lattice interval. Set $h=3/2$ and $\{v\}_h=v-h\floor{v/h}$, with
values in $[0,h)$. Define
\begin{align}
 G_k(u,z)&=z+\{u+k/2-z\}_h,\qquad
 a_{k,d}(u)=\EE_{k,d}G_k(u,X_k),\label{eq:phase}\\
 B_*(y)&=-\left(\tfrac13+\tfrac5{12}y^2\right)\phi(y),\qquad
 \KK_{k,d}=\sup_{u,y\in\R}
       |B_*(y)+\phi(y)a_{k,d}(u)|.\label{eq:latticepeak}
\end{align}
Here $G_k(u,z)$ is the least point of $u+k/2+h\Z$ at least $z$.

\begin{theorem}[Gaussian law for the increments]\label{thm:increments}
There are constants $\KK_d$ and $\xi_d$, for $0\le d\le\infty$,
such that for all $m\ge1$, uniformly in $d$,
\begin{equation}\label{eq:sharp}
 \delta_{m,d}=\frac{\KK_d}{\sqrt m}+O(m^{-1}),
 \qquad \frac{5\phi(0)}{6(1+\exp(1))}\le\KK_d\le C .
\end{equation}
For every $A>0$,
\begin{align}
 \sup_{0\le d\le\infty}|\KK_{m,d}-\KK_d|
       +|\KK_m-\KK_\infty|&\ll_A(m+1)^{-A},\label{eq:latticelimit}\\
 \sup_{0\le d\le\infty}|\EE_{m,d}X_m-\xi_d|
       +|\xi_m-\xi_\infty|&\ll_A(m+1)^{-A}.\label{eq:mean}
\end{align}
For integers $M\ge2m$, $w\in\R$ and $y=w/\sqrt M$, we have
uniformly in $m,M,w,d$
\begin{equation}\label{eq:smooth}
 \EE_{m,d}\surv\left(\frac{w+X_m}{\sqrt{M-m}}\right)
 =\surv(y)-\phi(y)\left(\frac{\xi_d}{\sqrt M}
     +\frac{5m(1-y^2)}{12M^{3/2}}\right)+O(m^{-1}).
\end{equation}
\end{theorem}

Gaussian smoothing in \eqref{eq:smooth} leaves a displacement
and the same third-order coefficient $5/12$ as in
\eqref{eq:profile}. For a strict cut there is also a rounding
term. It affects the two signs differently. For $s=\pm1$,
define $\delta^s_{m,d}$ and $\KK^s_{k,d}$ by replacing $|v|$
in the defining suprema by $\pos{sv}=\max(0,sv)$.
Thus $+$ measures the excess of the strict upper tail over
the Gaussian tail. We can evaluate both coefficients by a
finite calculation.

\begin{corollary}[The two sides of the Gaussian approximation]\label{cor:coefficient}
Write $U=\sup_u a_{k,d}(u)$ and $L=\inf_u a_{k,d}(u)$.
For the values $x_i$ of $X_k$ on cells of positive mass,
\begin{align}
 U&=\max_i\EE_{k,d}\big(X_k+h-\{X_k-x_i\}_h\big),\qquad
 L=\min_i\EE_{k,d}\big(X_k+\{x_i-X_k\}_h\big).\label{eq:finitephase}
\end{align}
With $w(c)=\max(0,1-6c/5)$ and $H(c)=e^{-w(c)}(c+5w(c)/6)$,
\begin{equation}\label{eq:finiteK}
 \KK^+_{k,d}=\phi(0)\pos{U-1/3},\qquad
 \KK^-_{k,d}=\phi(0)H(1/3-L).
\end{equation}
The limits $\KK^s_d=\lim_k\KK^s_{k,d}$ satisfy
\eqref{eq:latticelimit} with $\KK^s$ in place of $\KK$, and
\begin{equation}\label{eq:sided}
 \delta^s_{m,d}=\frac{\KK^s_d}{\sqrt m}+O(m^{-1}),\qquad
 \KK_d=\max(\KK^+_d,\KK^-_d)
\end{equation}
uniformly in $d$. We have
\[
 \KK^+_d\ge\phi(0)(\xi_d+5/12).
\]
If $\xi_d>1/12$, then $\KK^-_d\le\phi(0)/2<\KK^+_d$.
For every $c>1/12$ we have $\delta^+_{m,d}>\delta^-_{m,d}$
for all sufficiently large $m$, uniformly over $\xi_d\ge c$.
In particular $\xi_\infty>4/5$ and $\KK_\infty>73\phi(0)/60$.
The inequality $\xi_d>4/5$ also holds for all sufficiently large
finite $d$.
\end{corollary}

The maximum in the formula for $U$ uses the left limits at
the jumps, even when several cells give the same phase.
The estimates do not require that the constants for different
extra depths be distinct.

\subsection{Prior results and the role of the scalar asymptotic}

Theorems~\ref{thm:energy}--\ref{thm:increments},
Corollary~\ref{cor:coefficient} and Theorem~\ref{thm:front}
use one prior estimate about the
Syracuse law, Tao's fine-scale mixing bound
\cite[Proposition~1.14]{tao}. The numerical application after
Proposition~\ref{prop:entropy} also uses a density result for
a different gap law \cite[Theorem~2(2)]{mahler}.
The injectivity of a word at fixed binary duration used below is
closely related to Tao's Lemma~6.2. Weaver \cite[Lemma~3 and
Theorems~5, 8 and 9]{weaver9} gives counting and coding estimates
for the tilted law, studies cross terms from unequal first gaps,
and determines higher moment growth rates. See also the attribution
there to El Jaouhari \cite{jaouhari} for the quadratic bound on
$\CC_n$ and the sharp $L^p$ threshold. Weaver's Gaussian transition
in \cite[Theorem~1]{weaver9} concerns the ternary residue under
conditioning on a large \emph{real} intercept. Our threshold is on
the value of the ternary density itself.

Weaver \cite[Sections~7--9]{weaver146} proves $\CC_n\asymp n$ and
the positive critical tail in \eqref{eq:D}, identifying $2\mu\kappa$
with a branch interaction. Using the linear upper bound, JMDJYS
\cite[Theorem~1.1 and its corollary]{jmd} proves convergence of the
primitive energy to this constant by a cylinder overlap argument.
The total energy in \cite{jmd} is $\CC_n-1$. The affine-shift
identity in \cite[(29)]{weaver9}, also used in \cite{jmd}, groups
unequal first gaps by their difference.

Farrior and Sultanow \cite[Proposition~13.5, Corollary~13.27
and Table~6]{fs} give the higher moment route to a rapid error
and state the scalar estimates \eqref{eq:inc}--\eqref{eq:scalar}.
They explicitly flag the status of the stopped-shell and carry
arguments in that version. Their Sections~13.7--13.8 use reversed
binary words, Hellinger weights and an affine carry potential.
These ideas are relevant to our proof of separation in
Section~\ref{sec:affinity}. We estimate a fixed-length overlap of
two tilted rows. We bound the sum of weights from one initial
state by a one-step inequality and the sum into one final state
by parity. A pointwise bound for $\rho_n^2$ then lets us pass
directly to higher moments at finite depth. We use no stopped-shell
or first-passage estimate from \cite{fs}.

Avitia \cite[Lemma~3]{avitia} proves $L^1$ convergence of the
ordered interaction $J_n$ defined in \eqref{eq:Q}, as well as the
increment limit. Theorems~1 and~2 of \cite{avitia} give the
uniform first-order equivalence $V_{n,m}\sim m/n$ as
$m\to\infty$, and a stopped Brownian limit for the log densities
along a collision. The latter implies the uniform limit for $Z_n$.
That paper also estimates how much of a shared list can be
recovered from the common residue. In particular, for a full
shared list, Lemma~4 of \cite{avitia} compares the log density
under the tilted law with the independent sum up to an error
of order $\log m$ with probability tending to one. This already
implies the qualitative normal limit for $d=\infty$ in
Theorem~\ref{thm:increments}.

We take the qualitative limits and the scalar rates above as prior
results for purposes of comparison. The questions here are how
the \emph{signed} increments transport energy, what is lost in
the first-order projection formula, how the uniform law ends
on the scale $n^{-1/2}$, and what can be detected in a single
increment. We give proofs starting from Tao's
estimate so that the local and scalar conclusions have the same
analytic input. A difference equation for the clipped energy
will give both finite parts in \eqref{eq:parts} and the two-term
approximation \eqref{eq:profile}.

\emph{Individual residues.}
How much can a few cells contribute to the energy increment?
For any set $S$ of $K$ residues modulo $3^{n+1}$ we have
\[
 3^{-(n+1)}\sum_{x\in S} W_n(x)^2
       \ll K(n+1)(4/5)^n .
\]
Indeed, a nonzero residue modulo three fixes the parity of the
first gap. The largest probabilities of a parity class are
$2/3$ for the ordinary gaps and $4/5$ for the tilted gaps.
It follows that $\norm{Lf}_\infty\le 3(2/3)\norm f_\infty$
and $\norm{Pf}_\infty\le 3(4/5)\norm f_\infty$.
Thus the row $H_n=\sum_{i=0}^n P^i\rho_{n-i}$ of
Section~\ref{sec:higher} satisfies
\[
 3^{-n}\norm{H_n}_\infty
   \le \sum_{i=0}^n(4/5)^i(2/3)^{n-i}\le6(4/5)^n .
\]
Apply \eqref{eq:major} at the two adjacent depths and use
$W_n^2\le\rho_{n+1}^2+\rho_n^2$. Even a polynomial number of
cells therefore contributes exponentially little to $\Delta_n$.
The asymptotic formula for this Haar average alone gives no
control of the sign of $W_n$ along the orbit of a specified
positive integer.

\section{Finite rows and the square identity}\label{sec:rows}

\subsection{Two geometric recursions}

For a function $f$ put
\[
 \mathcal B f(x)=\one_{x\equiv2\bmod3}\,f((2x-1)/3).
\]
Both $L$ and $P$ are positive integral-preserving contractions
on $L^1$. More generally let $L_z=\sum_{j\ge0}(1-z)z^j T_{j+1}$
for $0<z<1$. If $f$ is of level $n$, $g=L_z f$ is the unique
row of level $n+1$ satisfying
\begin{equation}\label{eq:step}
 g(x)=z g(2x)+3(1-z)\mathcal B f(x).
\end{equation}
Indeed, iterate, using boundedness. The factor of three in
$T_e$ accounts for the measure of its image. In particular
$L=L_{1/2}$ and $P=L_{1/4}$. A finite evaluation of
\eqref{eq:step} uses the period $2\cdot3^n$ of doubling modulo
$3^{n+1}$ and divides the sum over that period by
$1-z^{2\cdot3^n}$.

For $0\le m\le n$, averaging on each class gives
\begin{equation}\label{eq:project}
 E_{m+1} L_z f=L_z E_m f,\quad
 E_m P^m f=\avg f r_m,\quad E_m\rho_n=\rho_m,\quad E_m r_n=r_m.
\end{equation}
For the first identity, on the supporting class of $T_e$ the
inverse affine map sends a class modulo $3^{m+1}$ onto a class
modulo $3^m$ and preserves normalized averages. Iteration proves
the other identities. In particular $E_nW_n=0$ and
\begin{equation}\label{eq:orth}
 \avg{(\rho_n-\rho_m)^2}=\CC_n-\CC_m,\qquad
 E_m\rho_n^2=\rho_m^2+\sum_{j=m}^{n-1}E_m W_j^2 .
\end{equation}

If $p_n(x)=3^{-n}\rho_n(x)$ on $\Z/3^n\Z$, write
$\widehat p_n(h)=\sum_x p_n(x)\exp(-2\pi i hx/3^n)$.
Parseval gives $\sum_h|\widehat p_n(h)|^2=\CC_n$.
Since $\widehat p_{n+1}(3h)=\widehat p_n(h)$, the sum over
$3\nmid h$ at level $n+1$ equals $\Delta_n$.

By \cite[Proposition~1.14, (1.26)]{tao}, applied to adjacent
levels,
\begin{equation}\label{eq:mix}
 \avg{|W_n|}\ll_A(n+1)^{-A}.
\end{equation}
Tao's oscillation here is the sum of absolute differences of
probability masses, with three equal pieces per parent mass.
We absorb $n=0$ into the constant. The series of absolute
increments is integrable. Its tails prove rapid $L^1$ convergence
and almost sure convergence to a nonnegative $\rho$ of integral
one. For each residue class the integral of $\rho$ over it is its
probability under \eqref{eq:law}, by \eqref{eq:project} and $L^1$
convergence. This proves the density assertion of
Theorem~\ref{thm:energy}.

\subsection{One affine comparison}

\begin{lemma}[Squares]\label{lem:squares}
For a real row $f$ of level $n$ put $g=Lf$. Then
\begin{equation}\label{eq:square}
 g^2=P\big(f^2+\tfrac23 f(\cdot)g(3\cdot+1)\big).
\end{equation}
In particular put
\begin{equation}\label{eq:Q}
 Q_n(x)=\rho_n(x)\rho_{n+1}(3x+1),\qquad
 J_n=\rho_{n+1}^2-P\rho_n^2 .
\end{equation}
Then $J_n=\tfrac23 P Q_n$ and
\begin{equation}\label{eq:ordered}
 J_n=\sum_{e\ne f} (2^{-e}T_e\rho_n)(2^{-f}T_f\rho_n),\qquad
 \Delta_n=\avg{J_n}=\tfrac23\avg{Q_n}.
\end{equation}
The sum is over ordered pairs of positive gaps.
\end{lemma}
\begin{proof}
Square $2g(x)=g(2x)+3\mathcal B f(x)$. In the cross term,
when $v=(2x-1)/3$ is integral, $g(2x)=g(3v+1)$.
The resulting equation is \eqref{eq:step} with $z=1/4$
and input $f^2+\tfrac23 f(\cdot)g(3\cdot+1)$. Also
$(2^{-e}T_e\rho_n)^2=3\cdot4^{-e}T_e(\rho_n^2)$.
Subtracting these squares leaves \eqref{eq:ordered}. Distinct
gaps still count separately when their maps agree on a finite
quotient. Integrate to finish.
\end{proof}

The same identity applies to $f=W_n$ and $g=W_{n+1}$.
Unlike $J_n$, the resulting interaction can change sign.
The next two sections prove the uniform higher moment estimate
for $Q_n$ that controls both interactions.

\section{Separation under the tilted law}\label{sec:affinity}

Write $\pi_k=3^{-k}r_k$ for the tilted probability masses.
We need a bound on their Hellinger affinity along one affine
relation. No ordinary density or mixing estimate occurs in this
bound.

\begin{proposition}[Tilted affinity]\label{prop:affinity}
For some $0<\theta<1$,
\begin{equation}\label{eq:affinity}
 \HH_k:=\sum_{0\le x<3^k}
       \sqrt{\pi_k(x)\pi_{k+1}(3x+1)}\ll\theta^k .
\end{equation}
\end{proposition}

\subsection{Reading two binary words}

A gap $e$ is a string of $e-1$ zeros followed by a one. Under the
tilted law the individual bits have probabilities $p_0=1/4$,
$p_1=3/4$. The maps for the bits are $F_i(x)=(3^ix+i)/2$,
$i=0,1$. In particular the probability of a gap is
$p_0^{e-1}p_1=3\cdot4^{-e}$. A word $w$ of $k$ bits, read from
the outside in, has mass $p(w)$ equal to the product of its
bit probabilities. Write $u(w)$ for the number of ones and
\begin{equation}\label{eq:num}
 F_w(x)=\frac{3^{u(w)}x+N_w}{2^k},\qquad
 N_{wi}=2N_w+i3^{u(w)},\qquad N_\varnothing=0.
\end{equation}
For $k$ at most the depth, the part of the tilted mass at $x$
with specified first $k$ bits is obtained by removing the bits
one at a time. A zero replaces $x$ by $2x$ at the same depth.
A one requires $x\equiv2\bmod3$ and replaces $x$ by $(2x-1)/3$
one level down. Each step incurs its bit probability. The
remaining row supplies the mass after the last removal.
The parts sum to the original mass by \eqref{eq:step}, and the
total of the part for $w$ is $p(w)$.

Keep an equation
\begin{equation}\label{eq:state}
 3^B y=3^A x+C,\qquad A,B\in\N,\quad \min(A,B)=0,\quad C\in\Z .
\end{equation}
The initial state is $s_0=(1,0,1)$. Removing $i,j$ on the two
sides gives a transition from $s=(A,B,C)$ to $s'=(A',B',C')$
if
\begin{equation}\label{eq:path}
 \begin{split}
 h&=\min(A+i,B+j),\quad A'=A+i-h,\quad B'=B+j-h,\\
 3^h C'&=2C+3^A i-3^B j .
 \end{split}
\end{equation}
We keep only integral $C'$. For each bit pair the new state is
unique if it exists. Conversely, from $s'$ and $i,j$ one
recovers $A-B=A'-B'-i+j$, hence $A,B,h,C$. Moreover $C'$ is
even exactly when $i=j$. The identity state $(0,0,0)$ cannot
be reached from a different state. Indeed an incoming pair
would have to be equal, so $A=B=0$ and then $C=0$.

This exact integer description applies to the sum
\eqref{eq:affinity}. Start with the representatives $x$ and
$y=3x+1$. The removal rules above preserve integrality whenever
both parts are positive, even if a new representative exceeds
the current modulus. Every contributing pair of words therefore
gives a path in \eqref{eq:path}.

\subsection{Bounds from the two ends}

Give a step $i,j$ weight $p_i$ for $i=j$ and $4z/9$ for
$i\ne j$. Write $w_z$ for the product of these weights along
a path. At $z=1$ this dominates the geometric mean of the two
word probabilities since $\sqrt{3}/4<4/9$.

\begin{lemma}[Path bounds]\label{lem:paths}
For an initial state $s\ne(0,0,0)$ and a finite set $\mathcal T$
of terminal states, the total $w_1$ of paths of length $k$ from
$s$ into $\mathcal T$ is at most
\begin{equation}\label{eq:paths}
 X^{100}(99/100)^k V(s)+X^{-1}\#\mathcal T\qquad(X>0),
\end{equation}
where $V$ is the positive function defined below. Paths are
counted with their bit labels.
\end{lemma}
\begin{proof}
For the incoming sum take $z_+=9/8$. From a terminal state
with even $C'$ the two possible equal labels have weights
$1/4,3/4$. For odd $C'$ the two unequal labels each have
weight $1/2$. Backwards uniqueness gives total incoming weight
at most one, also after $k$ steps.

For the outgoing sum take $z_-=10^{-5}$. Put
\[
 D_s=3^A+3^B,\quad E_s=D_s\one_{A\ne B},\quad U_s=\sqrt{|C|}.
\]
Call $s$ admissible for $11$ if $3\mid 2C+3^A-3^B$, and set
\[
 V(s)=U_s+
 \begin{cases}
   32 E_s &\text{if $11$ is admissible},\\
   16 E_s &\text{otherwise}.
 \end{cases}
\]
Off the identity $V\ge1$ and $D_s\le2V(s)$. The next values
of $V$ for matching pairs satisfy the following bounds.
A missing transition contributes zero.
\[
\begin{array}{c@{\qquad}cc}
 \toprule
 &00&11\\
 \midrule
 11\ \text{admissible}&(71/50)U_s+16E_s&(41/50)U_s+33E_s\\
 11\ \text{inadmissible}&(71/50)U_s+32E_s&0\\
 \bottomrule
\end{array}
\]
Indeed $00$ doubles $C$. If $A\ne B$ and $11$ was admissible,
it ceases to be admissible after this doubling, since
$3^A-3^B$ is a unit modulo three. A step $11$ gives
$U_{s'}\le\sqrt{2/3}\,U_s+\sqrt{|3^A-3^B|/3}$, whose second
term is at most $E_s$. Both equal pairs preserve $A,B$.
Multiplying the columns by $1/4,3/4$ and adding gives at most
$0.98V(s)$ in either row.

For any transition $D_{s'}\le3D_s$ and
$|C'|\le2|C|+D_s$. Thus $U_{s'}\le3V(s)$ and
$V(s')\le210V(s)$. Adding the two possible unequal pairs
costs at most $2(4/9)10^{-5}\cdot210V(s)$. The outgoing
weighted sum of $V(s')$ is at most $0.99V(s)$. Iteration and
$V\ge1$ give the outgoing bound $(99/100)^kV(s)$ for $w_{z_-}$.

If there are $d$ unequal pairs, $w_z=z^d w_1$. Since
$z_-z_+^{100}\ge1$, splitting at $z_+^d=X$ gives
$w_1\le X^{100}w_{z_-}+X^{-1}w_{z_+}$ on each path. Summing
the outgoing and incoming bounds proves \eqref{eq:paths}.
\end{proof}

\subsection{The possible terminal states}

\begin{proof}[Proof of Proposition~\ref{prop:affinity}]
Fix $\eta>1$ sufficiently close to one that
$\eta^{400}(99/100)<1$. A word of $k$ bits is good if
\begin{equation}\label{eq:good}
 \eta^{-k}\le 3^{4u(w)}/27^k\le\eta^k,\qquad
 N_w/3^{u(w)}\le\eta^k.
\end{equation}
The probability of failure is exponentially small. For the
first condition, the logarithm of the middle expression is a
sum of independent centered bounded variables. For either sign,
the one-step exponential moment at a small positive parameter
$p$ is less than $\eta^p$ by differentiation at zero.
For the second condition, the two expectations
\[
 \EE\frac{2^k}{3^{u(w)}}=1,\qquad
 \EE\frac{N_w}{3^{u(w)}}=k/4
\]
follow by prepending a bit. A one adds
$2^k/(3\cdot3^{u(w)})$ to the second variable when prepended
to $w$, and a zero leaves it unchanged. Markov's inequality
suffices.

Let $w,v$ be a good pair connected by a path from $s_0$.
For the terminal state, \eqref{eq:num} and \eqref{eq:path} give
\[
 h=\min(1+u(w),u(v)),\quad
 A'=1+u(w)-h,\quad B'=u(v)-h,\quad
 3^h C'=2^k+3N_w-N_v .
\]
Both ratios of $3^{u(w)}$ and $3^{u(v)}$ are at most
$\eta^{2k}$ by \eqref{eq:good}. Also
$2^k/3^{u(w)}\le\eta^k$ since $2^4<27$, and likewise for $v$.
Consequently $A',B'\le k+1$ and $|C'|\le5\eta^{3k}$.
There are at most $11(k+2)^2\eta^{3k}$ possible terminal states.

In \eqref{eq:affinity}, split the two masses into good and bad
parts. By Cauchy--Schwarz, terms involving a bad part cost at
most twice the square root of the probability of a bad word.
For the good parts use $\sqrt{\sum a_i}\le\sum\sqrt{a_i}$
on each side. For each pair $w,v$ the sum over $x$ is at most
$\sqrt{p(w)p(v)}$ by Cauchy--Schwarz. On the second side
$x\mapsto3x+1$ is injective into the finer quotient. A positive
contribution requires a path as above. Lemma~\ref{lem:paths}
with $X=\eta^{4k}$ now bounds the good contribution by
\[
 V(s_0)\big(\eta^{400}\cdot99/100\big)^k
    +11(k+2)^2\eta^{-k}.
\]
Both terms decay exponentially, as required.
\end{proof}

\section{Higher moments of the interaction}\label{sec:higher}

The tilted affinity involves $r_k$, whereas $Q_n$ is built from
the ordinary law. We bridge the two by keeping the binary duration
of an ordinary word. The resulting polynomial loss is harmless
because \eqref{eq:mix} holds for every power.

\subsection{A fixed-duration bound}

Set
\[
 H_n=\sum_{i=0}^n P^i\rho_{n-i},\qquad D_{d,k}=P^kH_d .
\]
Here $H_0=1$, $H_{n+1}=\rho_{n+1}+P H_n$ and $\avg{H_n}=n+1$.
The row $D_{d,k}$ collects the terms of $H_{d+k}$ with at least
$k$ initial tilted gaps.

\begin{lemma}[Comparison of squares]\label{lem:clock}
Pointwise,
\begin{align}
 \rho_n^2&\le64(n+1)H_n,\qquad \CC_n\le64(n+1)^2,\label{eq:major}\\
 \rho_{d+k}^2&\le128(d+k+1)D_{d,k}
 \quad\text{where }\rho_{d+k}\ge128(d+k+1)2^k .\label{eq:high}
\end{align}
\end{lemma}
\begin{proof}
For $n\ge1$, stop a binary word at its $n$th one. At a fixed
duration $t$ consider the words giving residue $x$ modulo $3^n$.
With $M$ their number, their contribution to the density is
$g_t=3^n M/2^t$. All their numerators in \eqref{eq:num} are
congruent to $2^t x$ modulo $3^n$. They are distinct. Indeed the
last bit is the parity of the numerator, and $n$ then determines
the power of three to subtract before dividing by two. Repetition
recovers the whole word. This is the fixed-duration spacing
argument of \cite[Lemma~6.2]{tao} and \cite[Lemma~3]{weaver9}.
For the sum of ranks used next see also the proof of
\cite[Theorem~8, before (24)]{weaver9}.

The last bit is one, so $N_w\ge3^{n-1}$. The number of these
numerators at most $N_w$ is at most
$1+N_w/3^n\le4N_w/3^n$. Summing their ranks gives
\[
 3^n M^2\le8\sum_w N_w,\qquad
 g_t^2\le8\sum_w\frac{3^n}{2^t}\frac{N_w}{2^t}.
\]
The sum is over words, including all with the same residue.
For a stopped word $N_w/2^t=\frac13\sum_{i=1}^n 3^i/2^{s_i}$.
Multiplication by $3^i/2^{s_i}$ changes the first $i$ density
factors from $3\cdot2^{-e}$ to $9\cdot4^{-e}$. Consequently the
sum over all durations of the last word sum is
$(H_n(x)-\rho_n(x))/3$. An upper bound by this quantity for
any finite set of durations suffices.

Retain $t<8n$. Cauchy--Schwarz bounds the square of the retained
density by $(64n/3)H_n$. The remaining density is at most
$3^n\PP(s_n\ge8n)\le6^n(3/4)^{8n}\le1$ since
$\EE(4/3)^{e_1}=2$. Its square is therefore at most $\rho_n$.
Adding the two parts proves \eqref{eq:major}, including the
immediate case $n=0$. Integrating gives the stated energy bound.

Since $3\cdot4^{-e}\le2\cdot2^{-e}$, positivity gives
$P^i\rho_{n-i}\le2^i\rho_n$. Thus
$H_{d+k}-D_{d,k}\le(2^k-1)\rho_{d+k}$. On the indicated set its
contribution to \eqref{eq:major} can be absorbed into half the
left side. This proves \eqref{eq:high}.
\end{proof}

\subsection{Simultaneously large values}

\begin{lemma}[A polynomial moment bound]\label{lem:rim}
There are $\theta_1\in(0,1)$ and $p\in(0,1)$ such that
\begin{equation}\label{eq:rim}
 \int_{Q_n>16^k} Q_n\,d\lambda\ll(n+2)^4\theta_1^k
 \quad(n,k\ge0),\qquad
 \avg{Q_n^{1+p}}\ll(n+2)^4 .
\end{equation}
\end{lemma}
\begin{proof}
Let $n=d+k$. By \eqref{eq:project},
$E_k D_{d,k}=(d+1)r_k$. On each class modulo $3^k$,
Cauchy--Schwarz applied to the two square roots gives
\begin{equation}\label{eq:twin}
 \int\sqrt{D_{d,k}(x)D_{d,k+1}(3x+1)}\,d\lambda(x)
 \le \sqrt3\,(d+1)\HH_k.
\end{equation}
Indeed on the class of $v$, the first function under the root
has integral $(d+1)\pi_k(v)$. For the second the integral is
$3(d+1)\pi_{k+1}(3v+1)$, by the change of variable $x\mapsto3x+1$.

Write $X=\rho_n(x)$ and $Y=\rho_{n+1}(3x+1)$. On $XY>16^k$,
if $X\le256(n+2)2^k$ then
\[
 XY\le16^{-k}X^2Y^2\le256^2(n+2)^2\,4^{-k}Y^2 .
\]
The same argument applies with $X,Y$ interchanged.
By \eqref{eq:major}, $\avg{X^2+Y^2}\le\CC_n+3\CC_{n+1}
\ll(n+2)^2$. If both values exceed $256(n+2)2^k$, use
\eqref{eq:high} at $(d,k)$ and $(d,k+1)$. Their product is
at most $128(n+2)$ times the integrand in \eqref{eq:twin}.
Proposition~\ref{prop:affinity} now gives the first bound.
If $k>n$ the set is empty since $\rho_j\le3^j$.
Choose $p\in(0,1)$ with $16^p\theta_1<1$. Sum over
$16^k<Q_n\le16^{k+1}$ and include $Q_n\le1$ to obtain the
second bound.
\end{proof}

\subsection{Removal of the polynomial loss}

\begin{proposition}[Higher interaction limits]\label{prop:product}
There exist $\delta>0$ and $J\in L^{1+\delta}$ such that, with
$Q(x)=\rho(x)\rho(3x+1)$,
\begin{align}
 \sup_n\avg{Q_n^{1+\delta}+J_n^{1+\delta}}&<\infty,\qquad
 Q\in L^{1+\delta},\label{eq:positive}\\
 \int\big(|Q_n-Q|^{1+\delta}+|J_n-J|^{1+\delta}\big)\,d\lambda
 &\ll_A(n+1)^{-A}.\label{eq:strong}
\end{align}
Both sequences also converge almost everywhere.
\end{proposition}
\begin{proof}
Put $Z=\sqrt{Q_n}$ and $Z'=\sqrt{Q_{n+1}}$ in this proof.
Subtract the products of square roots, use
$|\sqrt u-\sqrt v|^2\le|u-v|$ and apply Cauchy--Schwarz.
Since $\int f(3x+1)\,d\lambda(x)\le3\avg f$ for $f\ge0$, this gives
\[
 \avg{|Z'-Z|}\le \sqrt{3\avg{|W_n|}}+\sqrt{3\avg{|W_{n+1}|}} .
\]
This error is rapid. Let $p$ be as in Lemma~\ref{lem:rim},
$\delta=p/2$, and take $h=1$ or $1+\delta$.
For $M\ge1$ the derivative of $z^{2h}$ on $[0,M]$ is bounded
by $3M^2$. When the larger argument exceeds $M$, bound its
$2h$th power by its $(2+2p)$th power times $M^{-2(1+p-h)}$.
Thus
\[
 \avg{|Q_{n+1}^{h}-Q_n^h|}
 \ll M^2\avg{|Z'-Z|}
      +M^{-2(1+p-h)}(n+2)^4 .
\]
Given a desired power take $M$ to be a sufficiently large fixed
power of $n+2$, then use \eqref{eq:mix} at a higher power.
The errors are rapid, so their absolute tails are rapid.

This proves the uniform bound for the mixed products. For
$h=1+\delta$, use $|u-v|^h\le|u^h-v^h|$ for $u,v\ge0$
and sum differences. We obtain a bound for
$\avg{|Q_n-Q_m|^h}$ rapid in $n$, uniformly for $m\ge n$.
The almost sure convergence of $\rho_n$ also holds after
composition with $3x+1$, by the same change of variable. Fatou's
lemma gives the claim for $Q$.

For the other sequence note that if $G=\tfrac23 P F$, then
$G(x)=\tfrac14 G(2x)+\tfrac34(2\mathcal B F(x))$.
Convexity and integration give, for $h\ge1$,
\begin{equation}\label{eq:offmoment}
 \avg{|G|^h}\le\frac{2^h}{3}\avg{|F|^h}.
\end{equation}
Apply this to $Q_n$ and to differences. The adjacent $L^1$
errors for $J_n$ are summable, giving the almost sure limit
$J$, and Fatou again gives the stated power estimate.
\end{proof}

\section{The slope and the local constant}\label{sec:local}

\subsection{Positivity and the scalar expansion}

By \eqref{eq:ordered} and Proposition~\ref{prop:product},
$\Delta_n-\DD$ is rapid, where
\[
 \DD=\avg J=\tfrac23\avg Q .
\]
We give a positivity argument using only the $L^1$ approximation.
Write $F(v)=4v+1$. For every $k\ge1$ the gap $2k$ contributes
\[
 \rho_{n+1}(3v+1)\ge3\cdot4^{-k}\rho_n(F^k v),
 \qquad 3F^k v+1=4^k(3v+1).
\]
Take $j$ large enough that $\norm{\rho_n-\rho_j}_1<1/4$ for
all $n\ge j$ and put $k=3^j$. Then $F^k v\equiv v\bmod 3^j$
since $4^{3^j}\equiv1\bmod 3^{j+1}$. The map $F$ preserves Haar
measure, so $\norm{\rho_n\circ F^k-\rho_j}_1<1/4$ also.
For $u,v\ge0$ we have
\[
 uv\ge\min(u,v)^2\ge z-|u-z|-|v-z|-\tfrac14 .
\]
With $z=\rho_j$ this gives $\avg{\rho_n(\rho_n\circ F^k)}\ge1/4$.
Thus $\Delta_n\ge 4^{-k}/2$ for $n\ge j$ and $\DD>0$.

Since $\CC_0=1$, the sum of the increments gives
\[
 \CC_n-\DD n-\DD_0=-\sum_{j\ge n}(\Delta_j-\DD).
\]
The tail is absolutely convergent and rapid. This proves
\eqref{eq:inc} and \eqref{eq:scalar}. The relation with the critical
tail and the two finite parts will follow in Section~\ref{sec:tail}.

\subsection{Transport of squared differences}

The equality $W_{j+1}=LW_j$ and Lemma~\ref{lem:squares} give
\begin{equation}\label{eq:defect}
 \norm{W_{j+1}^2-PW_j^2}_1\le b_j,\qquad
 b_j=\tfrac23\int |W_j(v) W_{j+1}(3v+1)|\,d\lambda(v).
\end{equation}
Since $0\le\rho_{j+1}\le3\rho_j$, we have $|W_j|\le2\rho_j$.
The absolute product in \eqref{eq:defect} is at most $4Q_j$.
For $M\ge1$ its integral on $Q_j>M$ is $O(M^{-\delta})$ by
\eqref{eq:positive}. On the complement at least one of
$\rho_j(v),\rho_{j+1}(3v+1)$ is at most $M$, giving an integral
bounded by $2M(\norm{W_j}_1+3\norm{W_{j+1}}_1)$.
Taking $M$ to be a large power of $j+1$ proves that $b_j$ is rapid.

Iterating \eqref{eq:defect} by contraction gives
\[
 \norm{W_{d+m}^2-P^mW_d^2}_1\le\sum_{j\ge d} b_j .
\]
Project onto the first $m$ digits.
By \eqref{eq:project}, $E_m P^m W_d^2=\Delta_d r_m$.
Consequently the second norm in \eqref{eq:transport} is at most
\begin{equation}\label{eq:cost}
 c_d=\sum_{j\ge d} b_j+|\Delta_d-\DD| .
\end{equation}
Neither bound depends on $m$.

Inserting this estimate in \eqref{eq:orth} proves absolute $L^1$
convergence in \eqref{eq:B}, and bounds the error in
\eqref{eq:local} by $\sum_{j\ge d}c_j$. Taking means gives
$\avg{B_m}=\CC_m+\sum_{j\ge m}(\Delta_j-\DD)=\DD m+\DD_0$.
This proves Theorem~\ref{thm:local}.

It is convenient to set
\begin{equation}\label{eq:centered}
 F_m(f)=\tfrac12\norm{f-\avg f r_m}_1
       =\avg{\pos{f-\avg f r_m}} .
\end{equation}
The second equality follows from zero mean after centering.
This functional is $1$-Lipschitz in $L^1$ and unchanged upon adding
a multiple of $r_m$. Since $\CC_nV_{n,m}=F_m(E_m\rho_n^2)$,
\eqref{eq:local} proves \eqref{eq:fixedm}.

\section{The correction to total variation}\label{sec:tv}

Theorem~\ref{thm:local} already gives $\CC_n V_{n,m}=\CC_m-
S_m(\CC_m)+O(1)$, by \eqref{eq:orth}, \eqref{eq:cost} and
\eqref{eq:centered}. The bounded error is of the same size as the
constant term we want to retain. We first study $S_m(H)$, then
use transport a second time to reduce this error.

\subsection{Stabilization of the common mass}

For a list $w$ of $\ell$ gaps let $d_w$ be its contribution to
$\rho_\ell$. Thus $d_w$ equals $3^\ell 2^{-s_\ell}$ on the image
class of the list and is zero elsewhere. Squaring each contribution
before summing gives $r_\ell=\sum_w d_w^2$. In particular
$\sqrt{r_\ell}\le\rho_\ell$ and the supports agree.
For $1/2\le s\le1$ we have
\begin{equation}\label{eq:frac}
 \avg{r_t^s}\le q(s)^t,\qquad E_\ell r_{t+\ell}^s
       \le q(s)^t\rho_\ell^{2s}.
\end{equation}
Indeed, subadditivity gives the first bound with one-gap factor
$3^{2s-1}\sum_{e\ge1}4^{-es}=q(s)$. For the second, separate
the first $\ell$ gaps. On the image class the rest has normalized
average $\avg{r_t^s}$ after taking the power. Apply subadditivity
and use $\sum_w d_w^{2s}\le(\sum_w d_w)^{2s}$.
Taking $s=3/4$ gives $q(s)<1$. Hence, for some $c_0<1$,
\begin{equation}\label{eq:root}
 \avg{\sqrt{r_j}}\le\avg{r_j^{3/4}}^{2/3}\le c_0^j .
\end{equation}

For $x,y,u,v\ge0$ we use
\begin{equation}\label{eq:meet}
 0\le\min((x+y)^2,u^2+v^2)-\min(x^2,u^2)-\min(y^2,v^2)
 \le3(xv+yu).
\end{equation}
The lower bound follows by comparison with each entry of the
first minimum. If both $x\le u$ and $y\le v$, the difference is
at most $2xy$. If both inequalities are reversed, it is zero.
For $x\le u$, $y\ge v$, the difference is at most
$\min(2xy+y^2,u^2)$, bounded by $3yu$ on considering $y\le u$
and $y>u$. The other case follows by symmetry.

Use \eqref{eq:step} at $z=1/2,1/4$ in \eqref{eq:meet}, with
\[
 (x,y)=(3\mathcal B\rho_j(w),\rho_{j+1}(2w)),\qquad
 (u,v)=\sqrt H\,\big(3\sqrt{\mathcal B r_j(w)},\sqrt{r_{j+1}(2w)}\big).
\]
The integral of the middle expression of \eqref{eq:meet} is
$3(S_{j+1}(H)-S_j(H))$. Writing $X=\rho_j(z)$,
$Y=\rho_{j+1}(3z+1)$ now gives
\[
 0\le S_{j+1}(H)-S_j(H)
 \le\sqrt H\int\big(X\sqrt{r_{j+1}(3z+1)}+Y\sqrt{r_j(z)}\big)\,d\lambda(z).
\]
For $0\le v\le Y$ and $M\ge1$,
\[
 Xv\le M^2v+X/M+M^{-\delta}(XY)^{1+\delta}.
\]
Use the first term if $X\le M^2$, the last if $XY\ge M$ and
the middle one otherwise. Apply this and its symmetric version,
then \eqref{eq:positive} and \eqref{eq:root}. The integral is
$O(M^2c_0^j+M^{-1}+M^{-\delta})$. With $M$ growing exponentially
at a sufficiently small rate the bound decays exponentially.
Summation proves \eqref{eq:stable}.

\subsection{Two logarithmic bounds}

Since $q(1/2)=q(1)=1$, condition \eqref{eq:bases} forces
$1/2<s<1$. For nonnegative $x,y,z$ we use
\[
 \min(x^2,z)\le (x-y)^2+2(y^2)^{1-s}z^s .
\]
If $z\le y^2$ the last term suffices. Otherwise it is at least
$2y\sqrt z$, which suffices on considering $x\le\sqrt z$ and
$x\ge\sqrt z$ separately. Take $x=\rho_{t+\ell}$, $y=\rho_\ell$,
$z=Hr_{t+\ell}$, average and apply \eqref{eq:orth} and
\eqref{eq:frac} to get
\begin{equation}\label{eq:upper}
 S_{t+\ell}(H)\le\CC_{t+\ell}-\CC_\ell+2H^s q(s)^t\CC_\ell .
\end{equation}
Set $H=R^t$ and $\ell=kt$, where $k\ge1$ is a fixed integer
large enough that $\sqrt R\,c^{k+1}<1$ in \eqref{eq:stable}.
The last term of \eqref{eq:upper} tends to zero by \eqref{eq:bases}.
Thus $S(R^t)\le\DD t+O(1)$.

For the other direction we estimate the cost of putting a cap on
each interaction $J_{j-1}$ separately. Fix $0<u<1$. The integral
\[
 I_j(u)=\int\rho_j(\rho_j/r_j)^u\,d\lambda
\]
uses a zero integrand where $r_j=0$. By convexity of $x^{1+u}$,
on the support of $r_j$ we can bound the integrand by using
weights $d_w^2/r_j$ and arguments $1/d_w$, omitting zero terms.
It follows that
\begin{equation}\label{eq:penalty}
 I_j(u)\le\sum_w\avg{d_w^{1-u}}=g(u)^j,\qquad
 g(u)=\frac{(2/3)^u}{2-2^u}.
\end{equation}
The expression for $g$ comes from summation over one gap.

For $H>0$ and $M\ge1$, \eqref{eq:positive} gives
\begin{equation}\label{eq:cap}
 \avg{\pos{J_{j-1}-Hr_j}}
 \le M^2H^{-u}g(u)^j+O(M^{-\delta}).
\end{equation}
In fact the part with $J_{j-1}\ge M$ costs $O(M^{-\delta})$.
On $Hr_j<J_{j-1}<M$ we have
$J_{j-1}\le\min(M,\rho_j^2)\le M\rho_j$ and
$H^u\le M(\rho_j/r_j)^u$. This gives the first term.
Iterate $\rho_j^2=P\rho_{j-1}^2+J_{j-1}$, retain $r_t$ from
the initial value, and replace $J_{j-1}$ by $\min(J_{j-1},Hr_j)$
before applying $P^{t-j}$. The resulting sum is at most both
$\rho_t^2$ and $(1+tH)r_t$. Hence
\[
 0\le\CC_t-S_t(1+tH)\le
 \sum_{j=1}^t\avg{\pos{J_{j-1}-Hr_j}} .
\]
Choose $4/3<z<U$. Since $g(0)=1$ and
$(\log g)'(0)=\log(4/3)$, we may choose $u>0$ small and then
$h>1$ close to one so that $h^2\max(1,g(u))<z^u$.
With $M=h^t$ and $H=z^t$, the sum is exponentially small.
Eventually $1+tz^t\le U^t$, so $S(U^t)\ge\DD t-O(1)$.
Monotonicity in the multiplier, using the two consecutive
powers bracketing it in each bound, proves \eqref{eq:logH}.

\subsection{Passing from full to partial resolution}

Let $n=m+d$ and assume $m$ is large. Put
\[
 \ell=\floor{\frac{\log\CC_m}{\log65536}},\qquad
 e=\min(d,\ell),\qquad B=\ell\,256^{\ell+2}.
\]
Then $1\le\ell<m$, $\ell\asymp\log m$ and $B\ll \ell\sqrt{\CC_m}$.
By \eqref{eq:fixedm} we can replace $d$ by $e$ in
$F_m(E_m\rho_{m+d}^2)$ with an error rapid in $\ell$. Indeed there
is nothing to do for $d\le\ell$, and otherwise both expressions
are within a rapid error of $F_m(B_m)$.

Every unit $v\in\Z_3$ satisfies $r_t(v)\ge(9/256)^t$. To see this,
choose a gap $i$ equal to $1$ or $2$ with $2^i v\equiv1\bmod3$.
If $(2^iv-1)/3$ is a nonunit, increasing $i$ by two makes it a
unit. Iterate this choice, retaining a factor at least $9/256$
each time. On the nonunits both $\rho_{\ell+1}$ and $\rho_{\ell+2}$
vanish. Using $\rho_j\le3^j$ we obtain
\[
 W_{\ell+1}^2\le 256^{\ell+2}r_{\ell+2}.
\]
For $0\le j<e$, replace $W_{m+j}^2$ in \eqref{eq:orth} by
$P^{m+j-\ell-1}W_{\ell+1}^2$ and project onto level $m$.
By \eqref{eq:transport} the total $L^1$ error is rapid in $\ell$.
By positivity and \eqref{eq:project} the sum $f$ of these projected
replacements satisfies $0\le f\le B r_m$. We have proved
\[
 \CC_n V_{n,m}=F_m(\rho_m^2+f)+O_A((1+\ell)^{-A}).
\]

For large $m$ we have $2B\le\CC_m$. In the positive part in
\eqref{eq:centered} the perturbation $f-\avg f r_m$ is bounded
in absolute value by $B r_m$. Both positive parts vanish where
$\rho_m^2<\CC_m r_m/2$. On the complementary set,
$B r_m\le(2B/\CC_m)\min(\rho_m^2,\CC_m r_m)$. It follows that
\[
 |F_m(\rho_m^2+f)-F_m(\rho_m^2)|
 \le\frac{2B}{\CC_m} S_m(\CC_m)
 \ll \frac{(\log m)^2}{\sqrt m}.
\]
Since $F_m(\rho_m^2)=\CC_m-S_m(\CC_m)$, \eqref{eq:stable}
gives \eqref{eq:precise}.

By \eqref{eq:scalar} and \eqref{eq:logH} we first deduce
$V_{n,m}=m/n+O((\log m)/n)$. Now expand both energies in
\eqref{eq:precise}. The term $\DD_0 V_{n,m}$ can be replaced by
$\DD_0 m/n$ with an error $O((\log m)/m)$. This proves
\eqref{eq:projected}. Finally $\log\CC_m=\log m+O(1)$ gives
\eqref{eq:logm} and completes the proof of Theorem~\ref{thm:tv}.

\subsection{The entropy threshold and the coefficient of the logarithm}

A density for a different choice of gaps can improve the lower bound
in \eqref{eq:logm}. Give gap $e\ge1$ probability
$p_\theta(e)=\theta(1-\theta)^{e-1}$, where $0<\theta<1$.
Write $\nu_\theta$ for the resulting law in \eqref{eq:law} and
$f_{\theta,j}=L_{1-\theta}^j\one$ for its density on level $j$.
The one-gap entropy and the relative entropy with respect to
$p_{3/4}$ are
\[
 h(\theta)=-\log\theta-\frac{1-\theta}{\theta}\log(1-\theta),
 \qquad
 \mathcal I(\theta)=\log\frac{4\theta}{3}
          +\frac{1-\theta}{\theta}\log(4(1-\theta)).
\]
Indeed, the mean of $e-1$ is $(1-\theta)/\theta$.
Let $\theta_*$ be the unique solution of $h(\theta_*)=\log3$
in $(1/2,3/4)$. The endpoint values straddle $\log3$ and
$h'(\theta)=\theta^{-2}\log(1-\theta)<0$.
Put $I_*=\mathcal I(\theta_*)=(\log4)/\theta_*-2\log3$.

\begin{proposition}[Bounds from geometric gap laws]\label{prop:entropy}
For every $0<\eta<I_*$,
\begin{equation}\label{eq:entupper}
 S(H)\le\frac{\DD\log H}{\eta}+O_\eta(1),\qquad
 m-nV_{n,m}\le\frac{\log m}{\eta}+O_\eta(1).
\end{equation}
If $0<\theta<3/4$ and $\nu_\theta$ is absolutely continuous
with respect to $\lambda$, then for every $\eta>\mathcal I(\theta)$,
\begin{equation}\label{eq:entlower}
 S(H)\ge\frac{\DD\log H}{\eta}-O_{\theta,\eta}(1),\qquad
 m-nV_{n,m}\ge\frac{\log m}{\eta}-O_{\theta,\eta}(1).
\end{equation}
In particular, if there are parameters below $\theta_*$ tending
to $\theta_*$ for which $\nu_\theta$ is absolutely continuous, then
\begin{equation}\label{eq:entlimit}
 \lim_{H\to\infty}\frac{S(H)}{\log H}=\frac{\DD}{I_*},
 \qquad
 \lim_{m\to\infty}\frac{m-nV_{n,m}}{\log m}=\frac1{I_*}.
\end{equation}
All statements involving $n$ are uniform in $n\ge m$.
\end{proposition}

\begin{proof}
For $0<\theta<3/4$, $\mathcal I(\theta)>0$ by the strict
relative entropy inequality. Put
$s=-\log(1-\theta_*)/\log4$. Then $1/2<s<1$ and
$4^s-1=\theta_* /(1-\theta_*)$. Substitution of
$h(\theta_*)=\log3$ gives $\log q(s)=-sI_*$. Thus $R=e^\eta$
satisfies \eqref{eq:bases} for $0<\eta<I_*$.

For the lower bound write $f_j=f_{\theta,j}$. In
\eqref{eq:penalty} we can replace the numerator row $\rho_j$
by $f_j$, keeping the denominator $r_j$. For all sufficiently
small $u>0$,
\begin{equation}\label{eq:entcost}
 \int f_j(f_j/r_j)^u\,d\lambda\le g_\theta(u)^j,\qquad
 g_\theta(u)=
 \frac{\theta(4\theta/3)^u}{1-(1-\theta)(4(1-\theta))^u}.
\end{equation}
As before the integrand is zero off the common support.
In fact, if $d_{\theta,w}$ is the contribution of a list to $f_j$,
convexity with weights $d_w^2/r_j$ now uses arguments
$d_{\theta,w}/d_w^2$. On the image class this is the likelihood ratio
of the list under $p_\theta$ and $p_{3/4}$. Averaging gives
the $j$th power of
$\sum_e p_\theta(e)(p_\theta(e)/p_{3/4}(e))^u$, as claimed.
We have $g_\theta(0)=1$ and $(\log g_\theta)'(0)=\mathcal I(\theta)$.

Choose $\mathcal I(\theta)<\log x<\zeta<\eta$ and then $u>0$
with $g_\theta(u)<x^u$. We claim, for each fixed $M\ge1$, that
\[
 \mathcal R_j(M)=\{v\in\Z_3^\times:x^j r_j(v)\le M\}
 \quad\text{satisfies}\quad \lambda(\mathcal R_j(M))\longrightarrow0.
\]
Indeed, $r_j(2^iv)\le4^i r_j(v)$ by \eqref{eq:step}, for $j\ge1$.
For $\eps>0$ and each fixed $i\ge0$, splitting at
$f_j(2^iv)=\eps$ and using \eqref{eq:entcost} gives
\[
 \int_{\mathcal R_j(M)}f_j(2^iv)\,d\lambda(v)
 \le \eps+(4^iM/\eps)^u\big(g_\theta(u)/x^u\big)^j .
\]
Absolute continuity makes $f_j$ Cauchy in $L^1$. Indeed, these
are the cylinder averages of the density, and locally constant
functions are dense in $L^1$. Fix $k\ge1$ with
$\norm{f_k-f_j}_1\le\eps$ for $j\ge k$. We may replace $f_j$
on the left by $f_k$ at cost at most $\eps$. Average over
$0\le i<2\cdot3^{k-1}$. The powers of two run through the units
modulo $3^k$, since $2$ has order two modulo three and
$3^{l+1}$ exactly divides $4^{3^l}-1$ by induction.
The average of $f_k(2^iv)$ is therefore $3/2$ on the units.
Taking $j\to\infty$ with $k$ fixed gives
$\tfrac32\limsup_j\lambda(\mathcal R_j(M))\le2\eps$. This proves the
claim without a positivity assumption on the limiting density.

The cap loss at level $j$ is now bounded by
\[
 \avg{\pos{J_{j-1}-x^j r_j}}\le M\lambda(\mathcal R_j(M))+O(M^{-\delta})
\]
by \eqref{eq:positive}. Let $j\to\infty$ and then $M\to\infty$.
Summing these losses as in the proof of \eqref{eq:logH}, using
$x^j\le x^t$ for $j\le t$, gives
$\CC_t-S_t(1+tx^t)=o(t)$. Since $1+tx^t\le e^{\zeta t}$ eventually,
$t=\floor{\log H/\zeta}$ gives
$S(H)\ge(\DD/\zeta+o(1))\log H$. The strict inequality $\zeta<\eta$
absorbs the error. Equation~\eqref{eq:projected} proves the
second inequality of \eqref{eq:entlower}.
Finally $\mathcal I$ is continuous. Under the last hypothesis,
every $\eta>I_*$ is admissible in \eqref{eq:entlower} for some
fixed $\theta$. Letting $\eta$ approach $I_*$ from both sides
proves \eqref{eq:entlimit}.
\end{proof}

The threshold satisfies $0.6090897679<\theta_*<0.6090897680$
and $12.692714<1/I_*<12.692715$. Thus the normalized deficit
is eventually less than $12.692715$ unconditionally.
At $\theta=1/2$ we recover the lower coefficient
$1/\log(4/3)$. As a separate application, we use
\cite[Theorem~2(2)]{mahler}, which gives a density for
$\theta_0=110539/200000$. This yields, uniformly for
$n\ge m$ and all sufficiently large $m$,
\[
 \frac{m-nV_{n,m}}{\log m}>6.03949,
 \qquad 6.03949<1/\mathcal I(\theta_0)<6.03950 .
\]
These parameter bounds follow, for example, by bracketing the
logarithms with the series for $\log((1+y)/(1-y))$.
The interval in \cite{mahler} stops short of $\theta_*$.
Weaver \cite[Theorem~1(1)]{weaver135} proves singularity
at $\theta_*$ itself. The approximation hypothesis in
\eqref{eq:entlimit} remains a separate question.

\subsection{A double logarithm in the upper bound}

At the critical exponent the condition in \eqref{eq:bases}
becomes an equality. We can still use this exponent, and gain
a term tending to infinity below the corresponding straight
line in $\log H$. Put
\[
 s_*=\frac{-\log(1-\theta_*)}{\log4},\qquad
 \Lambda_j=e^{I_*j}(j+1)^{3/(2s_*)},\qquad
 T(H)=\frac{\log H-\tfrac{3}{2s_*}\log\log H}{I_*}
 \quad(H>1).
\]

\begin{theorem}[An upper bound at the entropy threshold]\label{thm:front}
For $j\ge0$ and $z\ge0$ we have
\begin{equation}\label{eq:front}
 \avg{\min(1,4^{-z}\Lambda_j r_j)}
       \ll (1+z)4^{-s_* z}.
\end{equation}
In particular $\sup_j\avg{(\Lambda_j r_j)^p}<\infty$
for every $0<p<s_*$. There is an absolute constant $C$ such that
\begin{equation}\label{eq:double}
 S(H)\le\DD T(H)+C\quad(H>1),\qquad
 m-nV_{n,m}\le T(m)+C\quad(n\ge m\ge2).
\end{equation}
\end{theorem}

The theorem requires no density hypothesis. We do not know
whether the double logarithm has the optimal coefficient.
In the coordinate $s_*\log\Lambda_j$, the shift from the linear
term is $\tfrac32\log(j+1)$. The same factor occurs in the
centering of the minimum of a non-lattice branching random walk
in the boundary case, as in \cite[Theorem~1.1]{aidekon}. Here the
inverse branches use the same ternary input. The proof below
uses a deterministic inequality for their truncated sum.

\begin{proof}
\emph{A centered recursion.}
Write $\tau=1-\theta_*$, $w=-\log\tau$ and $c=\tau/\theta_*$.
For $x\in\R$ let
\[
 u_j(x)=e^{-wx}\avg{\min(1,e^{I_*j}4^x r_j)},\qquad
 b_j=\frac{3}{2w}\log(j+1).
\]
We first prove
\begin{equation}\label{eq:wallgoal}
 u_j(b_j-z)\ll(1+z)(j+1)^{-3/2}\qquad (z\ge0).
\end{equation}
Since $\avg{r_j}=1$, we have
$0\le u_j(x)\le\min(e^{-wx},e^{I_*j+(\log4-w)x})$.
The identities
\[
 I_*+\log(9/4)=c\log4,\qquad e^{wc}=3\theta_*
\]
follow from the entropy equation. Apply \eqref{eq:step} with
$z=1/4$ there. Truncating at one preserves order and is
subadditive. The two terms have coefficients $1/4$ and $9/4$
before truncation, and the second term is supported on one
of the three classes. Thus
\begin{equation}\label{eq:heat}
 \tau u_{j+1}(x-1)\le u_{j+1}(x)
 \le\tau u_{j+1}(x-1)+\theta_* u_j(x+c).
\end{equation}
The displacements cancel since $\theta_*c=\tau$.

\emph{Square sums.}
Fix any real $v$ and take the lattice
$\mathcal G_j=v-cj+\Z$ at time $j$. In the following sums
$x$ runs over $\mathcal G_j$. Set
\[
 L_j=\sum_x u_j(x),\quad N_j=\sum_x u_j(x)^2,\quad
 D_j=\sum_x(u_j(x)-u_j(x-1))^2,\quad
 U_j=\sup_x u_j(x).
\]
All sums converge by the exponential bounds on the two tails.
The estimates will be independent of $v$.
Taking suprema gives $U_{j+1}\le U_j\le1$.
By \emph{both} inequalities in \eqref{eq:heat} we may square
$u_{j+1}(x)-\tau u_{j+1}(x-1)\le\theta_*u_j(x+c)$.
Summing, using invariance under a unit shift, gives
\[
 N_{j+1}+\frac{\tau}{\theta_*^2}D_{j+1}\le N_j .
\]
Telescoping $u_j(x)^2$ from the left and applying
Cauchy--Schwarz gives $U_j^4\le4N_jD_j$. Consequently
\begin{equation}\label{eq:fourth}
 (j-k)U_j^4\le 16 N_k^2 \qquad (0\le k<j)
\end{equation}
by summing over levels $k+1,\ldots,j$ and using $\tau>1/4$.

\emph{First moments.}
Write $d_j(x)=\pos{b_j-x}$ and
$M_j=\sum_x(c+d_j(x))u_j(x)$. Then
\begin{align}
 M_{j+1}&\le M_j+(b_{j+1}-b_j)L_j+O((j+2)^{-3/2}),
   \label{eq:firstmoment}\\
 L_j&\le M_j/R+(R+1)U_j+O((j+1)^{-3/2})\qquad (R>0).
   \label{eq:masssplit}
\end{align}
For the first inequality multiply \eqref{eq:heat} by
$d_{j+1}(x)$ and sum. In the first translated sum use
\[
 d_{j+1}(x+1)\le d_{j+1}(x)-1+\one_{x\ge b_{j+1}-1},
\]
and in the other use $d_{j+1}(x-c)\le d_j(x)+c+b_{j+1}-b_j$.
The indicator costs $O(e^{-wb_{j+1}})$ by geometric summation.
Moving terms to the left and dividing by $\theta_*$ proves
\eqref{eq:firstmoment}. Splitting the lattice at $b_j-R$ and
$b_j$ proves \eqref{eq:masssplit}.

We give the details closing these estimates. Fix a horizon $n$
and set $K=1+\max_{i\le n} M_i$. For a sufficiently large
absolute $A$ we claim
\[
 U_j\le AK/(j+1)\qquad(0\le j\le n).
\]
This holds for $j+1\le A$. Otherwise let $k=\floor{j/2}$
and use the induction hypothesis at $k$. With
$R=\sqrt{(k+1)/A}>1/\sqrt2$, \eqref{eq:masssplit} gives
$L_k\ll\sqrt A\, K/\sqrt{k+1}$. Thus
$N_k\le L_k U_k\ll A^{3/2}K^2/(k+1)^{3/2}$.
By \eqref{eq:fourth}, $U_j\ll A^{3/4}K/(j+1)$,
which closes the induction since the implicit constant is
independent of $A$.

Taking the horizon equal to $j$ and writing $K_j$ for the
resulting $K$, we get $L_j\ll K_j/\sqrt{j+1}$ by
\eqref{eq:masssplit}. Since $b_{j+1}-b_j\ll1/(j+1)$,
\eqref{eq:firstmoment} implies
$K_{j+1}\le K_j(1+O((j+1)^{-3/2}))$. The initial value is
uniformly bounded by the two exponential tails. The product
therefore stays bounded. We have proved $u_j(x)\le A_0/(j+1)$
for every real $x$ and some $A_0\ge1$.

\emph{The estimate near $b_n$.}
Fix $n\ge1$, put $r=\sqrt{n+1}$ and for
$\floor{n/2}\le j\le n$ define the quadratic function
\[
 W(j,z)=r+2A_0\big(4(n-j)+(z+1)(80r-16(z+1))\big).
\]
We claim $r^4u_j(b_n-z)\le W(j,z)$ on $-1\le z\le r+1$.
Indeed $r^4u_j\le2A_0 r^2$ throughout this time interval.
This suffices at the initial time, since
$4(n-\floor{n/2})\ge r^2$, and for $r\le z\le r+1$,
since the quadratic term inside the parentheses is then at
least $r^2$. On $-1\le z\le0$, the exponential bound
$u_j(b_n-z)\le e^{-wb_n}=r^{-3}$ suffices.

On the interior $0<z<r$,
\[
 W(j,z)-\tau W(j,z+1)-\theta_*W(j-1,z-c)
 =2A_0\big(16(\tau+\theta_*c^2)-4\theta_*\big)\ge0.
\]
Here $0<c<1$. At each new time $j$, apply \eqref{eq:heat}
successively from right to left in $z$, one unit at a time.
The comparison follows by induction since only the argument
$z+1$ is needed at the same time. Taking $j=n$ gives
\eqref{eq:wallgoal} on $0\le z\le r+1$. For $z>r+1$ use
$u_n\le A_0/r^2$, and for $n=0$ use $u_0\le1$.

Since $e^{I_*j}4^{b_j}=\Lambda_j$, we obtain \eqref{eq:front}.
For $0<p<s_*$ and $y\ge0$ use
\[
 y^p\le1+\sum_{k\ge0}4^{(k+1)p}\min(1,4^{-k}y).
\]
For $y\ge1$ the term with $4^k\le y<4^{k+1}$ suffices.
Apply this to $\Lambda_j r_j$ and sum \eqref{eq:front} over
integer $z=k$ with these weights to get the moment bound.

\emph{The cost of a prefix.}
We return to \eqref{eq:upper}. For the rest of this proof set
$p=2/3<s_*$, using the bracket for $\theta_*$ above. Retain
each list of length $\ell$ in the proof of \eqref{eq:frac}.
With $d_w$ as at the start of this section, put
\[
 Z_\ell^*=\sum_{|w|=\ell}d_w^{4/3},\qquad
 \Psi_\ell=\avg{Z_\ell^*\rho_\ell^{2/3}}.
\]
Then $Z_\ell^*\le\rho_\ell^{4/3}$ and
$\avg{Z_\ell^*}=q(p)^\ell$ with $q(p)<1$. We claim
$\sup_\ell\Psi_\ell<\infty$. The analogue of \eqref{eq:step} is
\[
 Z_{j+1}^*(v)=2^{-4/3}Z_{j+1}^*(2v)
                  +(3/2)^{4/3}\mathcal B Z_j^*(v),
\]
since each list either starts with gap one or has its first
gap reduced by one. For $\rho_{j+1}^{2/3}$ use subadditivity
with the corresponding powers of the two coefficients.
On multiplying and averaging, the two products from the same
branch give $\Psi_{j+1}/4$ and $3\Psi_j/4$.
Thus, for $X=\rho_j(v)$, $Y=\rho_{j+1}(3v+1)$,
\[
 \Psi_{j+1}\le\Psi_j+
 \avg{Z_j^*(v)Y^{2/3}+Z_{j+1}^*(3v+1)X^{2/3}} .
\]
In this inequality each mixed coefficient before averaging is
at most $9/4$, and the image class contributes a factor $1/3$.

To see summability, for $0\le Z\le X^{4/3}$ and $R\ge1$ use
\[
 ZY^{2/3}\le R^6Z+R^{-2}
              +R^{-2\delta}\big(X^2+(XY)^{1+\delta}\big).
\]
The first term covers $Y\le R^9$. If $Y>R^9$ and $XY<R^3$,
then $X<R^{-6}$. Otherwise, when $XY\ge R^3$,
use $XY\le R^{-3\delta}(XY)^{1+\delta}$.
In both remaining cases cube the left side and bound it by
$X^2(XY)^2$. Apply the same argument with $X,Y$ interchanged.
The means of the two $Z^*$ terms are at most $q(p)^j$ and
$3q(p)^{j+1}$, respectively. The mean of $X^2+Y^2$ is
$O(j+1)$ by \eqref{eq:scalar}. Take $R=d^j$ with $d>1$
so close to one that $d^6q(p)<1$, and use \eqref{eq:positive}.
This proves the claim.

\emph{Combining the estimates.}
The prefix calculation gives
$E_\ell r_{j+\ell}^p\le\avg{r_j^p}Z_\ell^*$.
In the proof of \eqref{eq:upper}, this yields
\[
 S_{j+\ell}(H)\le\CC_{j+\ell}-\CC_\ell+
           2H^p\avg{r_j^p}\Psi_\ell .
\]
Set $H=\Lambda_j$ and let $\ell\to\infty$ to get
$S(\Lambda_j)\le\DD j+O(1)$. For $H>1$ choose the least $j$
with $H\le\Lambda_j$. We have $j\ge1$ and
\[
 I_*(j-1)+\frac{3}{2s_*}\log j <\log H
 \le\left(I_*+\frac{3}{2s_*}\right)j .
\]
Hence $j\le T(H)+O(1)$, giving the first bound in
\eqref{eq:double}. The second follows from
\eqref{eq:projected} and $\log\CC_m=\log m+O(1)$, enlarging
the constant at bounded $m$ by the uniform comparison at the
start of this section.
\end{proof}

\section{The finite part at the critical exponent}\label{sec:tail}

We next pass from the depth variable to the size of a density
value. The same equation will apply at fixed threshold and at
the moving upper endpoint. In particular it will determine the
two distinct constants in \eqref{eq:parts}.

\subsection{A difference equation for truncated squares}

Put $p_t(v)=\min(v^2,t^2)$ for $v,t\ge0$ in this section and set
\[
 G_n(x)=\avg{p_{e^x}(\rho_n)}=\CC_n-T_n(x),\qquad
 G(x)=\avg{p_{e^x}(\rho)}.
\]
As $p_t$ is $2t$-Lipschitz, $G_n$ tends to $G$ uniformly on
every half-line bounded above. For a sequence of functions $f$
and a single function $h$ write
\begin{align*}
 (\LL f)_n(x)&=4f_{n+1}(x)-f_{n+1}(x+a)-3f_n(x-b),\\
 \LL_0 h(x)&=4h(x)-h(x+a)-3h(x-b).
\end{align*}

\begin{lemma}[Truncation error]\label{lem:charge}
For some $\nu>0$ and $C<\infty$,
\begin{equation}\label{eq:charge}
 (\LL T)_n(x)=3\Delta_n-(\LL G)_n(x)=e_n(x),\qquad
 0\le e_n(x)\le C e^{-\nu x}\quad(n\ge0,\ x\ge0).
\end{equation}
\end{lemma}
\begin{proof}
Take $X=\rho_n(v)$ and $Y=\rho_{n+1}(3v+1)$. For $t=e^x$ define
\[
 D_t(X,Y)=\tfrac13\big(6XY-p_{2t}(3X+Y)+p_{2t}(3X)+p_{2t}(Y)\big).
\]
Then $e_n(x)=\avg{D_t(X,Y)}$. Indeed, in $4G_{n+1}(x)$ apply
$p_{2t}$ to $2\rho_{n+1}(w)$ and use \eqref{eq:step}.
The doubled argument contributes $G_{n+1}(x+a)$ and the branch
square contributes $3G_n(x-b)$. On the branch $w=(3v+1)/2$
the change of variable contributes $1/3$, leaving
$2\avg{XY}-\avg{D_t(X,Y)}$ for the cross term. Now use
\eqref{eq:ordered}.

We have $0\le D_t(X,Y)\le3XY$. For the lower bound, if either
summand $3X,Y$ reaches $2t$, the sum is capped too. Otherwise
use $p_{2t}(3X+Y)\le(3X+Y)^2$. For the upper bound, subtracting
the capped square of the sum from the two capped squares leaves
at most $\min(3X,Y)^2\le3XY$. Also $D_t=0$ if $3X+Y\le2t$.
For $M\ge1$ the part with $XY\ge M$ costs $O(M^{-\delta})$
by \eqref{eq:positive}. The rest costs $O(M/t)$ since
$\avg{3X+Y}\le6$. Take $M=t^{1/(1+\delta)}$ to get the claim
with $\nu=\delta/(1+\delta)$.
\end{proof}

\subsection{A half-line comparison}

Recall $\alpha=\DD/\mu$ and put $U(x)=G(x)-\alpha x$.
Since $\LL_0(\alpha x)=3\DD$, passage to the limit in
\eqref{eq:charge} gives
\begin{equation}\label{eq:lap}
 -Ce^{-\nu x}\le\LL_0 U(x)\le0\qquad(x\ge0).
\end{equation}
We record the elementary comparison we shall use twice.

\begin{lemma}\label{lem:half}
If $f$ is bounded above on $[y-b,\infty)$ and $\LL_0 f\le0$
on $[y,\infty)$ then
\[
 \sup_{t\ge y-b}f(t)\le\sup_{y-b\le t\le y}f(t).
\]
\end{lemma}
\begin{proof}
For $r>0$ set $h(t)=f(t)-r(t-y+b)$ and let $M$ be the supremum
of $h$ on the half-line. For $t\ge y$,
$4h(t)\le4M-3\mu r$. Thus $M$ is the supremum on the initial
strip and is bounded above by the right side in the lemma.
Let $r$ tend to zero at each fixed $t$.
\end{proof}

We have $G(x)=o(e^x)$ as $x\to\infty$, since
$G(x)\le\CC_j+2e^x\norm{\rho-\rho_j}_1$ for each $j$.
Also
\begin{equation}\label{eq:wall}
 \LL_0 e^x=0,\qquad
 \LL_0 e^{-\nu x}\le-3\mu\nu e^{-\nu x}
\end{equation}
by $e^z\ge1+z$ for the second bound. Thus for a sufficiently
large fixed $K$ and any $\eps>0$ the function
$|U(x)|+K e^{-\nu x}-\eps e^x$ satisfies Lemma~\ref{lem:half}
with $y=0$. Here $\LL_0|U|\le|\LL_0U|$ by the triangle inequality.
Its upper bound on $[-b,0]$ is independent of $\eps$.
Letting $\eps$ decrease to zero proves that $U$ is bounded
on $[0,\infty)$.

\subsection{Eliminating the translation error}

Let $d(x)=U(x+a+b)-U(x)$, so $\LL_0 d(x)\to0$.
Choose $x_i\to\infty$ with $d(x_i)\to M=\limsup_{x\to\infty}d(x)$.
The equality
$4d(x_i)=d(x_i+a)+3d(x_i-b)+o(1)$ forces both translated values
to tend to $M$. Induction gives the same limit after every fixed
number of translations by $a$ and $-b$. For each $k\ge1$ sum the
$k$ differences at $x_i-kb+j(a+b)$, $0\le j<k$. Their sum
equals $U(x_i+ka)-U(x_i-kb)$. Taking $i\to\infty$ and then
$k\to\infty$ gives $M=0$ by boundedness. The argument applied to
$-d$ gives $d(x)\to0$.

Now $U(x+a)-U(x-b)\to0$, so \eqref{eq:lap} gives
$U(x+s)-U(x)\to0$ for $s=a,-b$, hence for their integer span.
This group is dense since a rational relation between $\log2$
and $\log(3/2)$ would contradict unique factorization.
Monotonicity of $G$ squeezes $G(x+s)-G(x)$ between the differences
at any two such shifts bracketing $s$. Thus
\begin{equation}\label{eq:translate}
 G(x+s)-G(x)\longrightarrow\alpha s .
\end{equation}
The convergence is uniform on compact intervals of $s$, by
bracketing with a fixed fine grid. In particular
$\sup_{y-b\le t\le y} U(t)=U(y)+o(1)$.
Apply Lemma~\ref{lem:half} to $U$ at $y$ using \eqref{eq:lap}
and take $y$ tending to infinity along a sequence attaining the
lower limit. The upper limit is at most this lower limit.
We have proved $U(x)\to\Gamma$ for a finite $\Gamma$.

For clarity, a difference of capped moments also gives the
\emph{strict} tail. For any $h>0$,
\begin{equation}\label{eq:layers}
 \frac{G(x+h)-G(x)}{e^{2h}-1}
 \le e^{2x}\lambda\{\rho>e^x\}
 \le\frac{G(x)-G(x-h)}{1-e^{-2h}} .
\end{equation}
Both inequalities hold before integration, with the indicator
of the strict upper set. By \eqref{eq:translate}, first letting
$x$ tend to infinity and then $h$ to zero gives $\kappa=\alpha/2$.
The hard truncation is $G(x)-e^{2x}\lambda\{\rho>e^x\}$.
Thus $\gamma=\Gamma-\kappa$, proving \eqref{eq:D} and
\eqref{eq:parts} and completing Theorem~\ref{thm:energy}.

\section{The upper endpoint}\label{sec:edge}

We now approximate the finite rows in \eqref{eq:charge}.
The calculation has two parts. First we choose a Gaussian
approximation that satisfies the equation up to an error
summable in depth. There is one free constant. We then determine
it by matching on a fixed strip and prove that no bounded error
from the initial row persists.

\subsection{Cancellation in the difference equation}

For any fixed $\beta$ write
\[
 B(y)=\beta\surv(y)-\frac{5A_*}{12}y\phi(y).
\]
Here and below the definition of $y$ in \eqref{eq:y} uses the
depth of the row being evaluated. The following estimate explains
the last term of \eqref{eq:profile}.

\begin{lemma}\label{lem:cancel}
Uniformly in $x\in\R$ and $n\ge1$,
\[
 \big|(\LL\NN(\cdot\,;\beta))_n(x)\big|\ll_\beta(n+1)^{-3/2}.
\]
\end{lemma}
\begin{proof}
Use $t=1/\sqrt{n+1}$, $y=(x-\mu(n+1))t/\sigma$,
$z=y-t/2$ and $d=(1-t^2)^{-1/2}$. The standardized coordinates
at $(n+1,x+a)$ and $(n,x-b)$ are respectively $y+3t/2$ and $dz$,
since $a/\sigma=3/2$ and $(b-\mu)/\sigma=1/2$.
We have
\begin{align*}
 d^{-1}\psi(dz)&=\psi(z)-\tfrac12t^2\phi(z)+O(t^4),\\
 B(dz)&=B(z)+\tfrac12 t^2 zB'(z)+O_\beta(t^4).
\end{align*}
For uniformity, take Taylor expansions in $t^2\in[0,1/2]$ with
$z$ fixed. The derivative of $s^{-1}\psi(sz)$ with respect to $s$
is $-s^{-2}\phi(sz)$. The second derivatives needed for both
remainders are bounded uniformly since $1\le d\le\sqrt2$ and
a polynomial times a Gaussian is bounded.

Next use $\psi'=-\surv$, $\psi''=\phi$, $\psi'''=-y\phi$.
Expanding the translations at $y$ gives
\begin{align}
 4\psi(y)-\psi(y+3t/2)-3d^{-1}\psi(dz)
   &=\tfrac54 t^3 y\phi(y)+O(t^4),\label{eq:jet}\\
 4B(y)-B(y+3t/2)-3B(dz)
   &=-\tfrac32 t^2(B''(y)+yB'(y))+O_\beta(t^3).\notag
\end{align}
In \eqref{eq:jet} the pure translations contribute
$-3t^2\phi(y)/2+t^3 y\phi(y)/2$ through degree three.
The term $3t^2\phi(z)/2$ cancels the quadratic and supplies
the other $3t^3 y\phi(y)/4$. The remainders are uniform by
boundedness of $\psi^{(4)},\phi'',B'''$ and $(yB'(y))'$.
Now
\[
 B''(y)+yB'(y)=\tfrac56 A_* y\phi(y).
\]
Multiplying \eqref{eq:jet} by $A_*/t$ and adding the second
expansion cancels the terms of degree two, as required.
\end{proof}

\subsection{Removing the initial discrepancy}

We use two comparisons. Suppose $f_N\le0$ on $[X-b,\infty)$
and for every $n\ge N$ we have $f_n\le0$ on $[X-b,X]$ and
for all sufficiently large $x$ (depending on $n$). If
$(\LL f)_n(x)\le0$ for $n\ge N$, $x\ge X$, then $f_n\le0$
throughout this region. Indeed, induct on $n$. A positive value
$f_{n+1}(x)$ with $x\ge X$ would give
$f_{n+1}(x+a)\ge4 f_{n+1}(x)$ and then positive values
arbitrarily far to the right.

To handle a bounded initial error on a compact interval we need
a positive function tending uniformly to zero with $n$.

\begin{lemma}\label{lem:pulse}
Set
\[
 \WW_n(x)=\frac{(n+64)^{7/8}}{5(n+64)+((x-\mu n)/\sigma)^2}.
\]
Then $\LL\WW\ge0$ and $0<\WW_n(x)\le(n+64)^{-1/8}/5$.
\end{lemma}
\begin{proof}
Only the difference inequality needs proof. Write $s=n+1+64$,
$u=(x-\mu(n+1))/\sigma$. The other two positions are $u+3/2$
and $u-1/2$. By concavity $(1-1/s)^{7/8}\le1-7/(8s)$, so
it suffices to check
\[
 \frac4{5s+u^2}\ \ge\
 \frac1{5s+(u+3/2)^2}+
 \frac{3(1-7/(8s))}{5(s-1)+(u-1/2)^2}.
\]
Multiplying the difference by $s$ times the three positive
denominators gives
\[
 \frac{21}{8}u^2(u+3/2)^2+
 \frac{s}{32}\left(72(u-71/12)^2+180s-5887/2\right),
\]
which is nonnegative for $s\ge64$.
\end{proof}

\subsection{Matching at a fixed threshold}

Take $\beta=\DD_0-\Gamma$ and put $R_n(x)=T_n(x)-\NN_n(x;\beta)$.
For each fixed $X$ we have
\begin{equation}\label{eq:match}
 R_n(x)=\Gamma-U(x)+o(1)\qquad(n\to\infty,\ x\le X)
\end{equation}
uniformly. Indeed $G_n\to G$ there and \eqref{eq:scalar} applies.
Also $\psi(y)=-y+\psi(-y)$, and as $n\to\infty$,
$y\le-c\sqrt n$ for some $c>0$. Since $0\le\psi(v)\le\phi(v)$
for $v\ge0$, this gives
$\NN_n(x;\beta)=\DD n-\alpha x+\beta+o(1)$.
In the other direction, for each fixed $n\ge1$, $R_n(x)\to0$
as $x\to\infty$, since $\rho_n\le3^n$.

By Lemmas~\ref{lem:charge} and \ref{lem:cancel}, for sufficiently
large fixed $P_1,P_2>0$ the functions
\[
 M_n(x)=|R_n(x)|+P_1e^{-\nu x}+P_2/\sqrt n
\]
satisfy $(\LL M)_n(x)\le0$ for $n\ge1$ and $x\ge0$.
Indeed $\LL |R|\le|\LL R|$, \eqref{eq:wall} absorbs the
exponential error, and
$3((n+1)^{-1/2}-n^{-1/2})\le-\tfrac32(n+1)^{-3/2}$.

Fix $\eps>0$. Choose $X$ sufficiently large and then $N$
sufficiently large that for all $n\ge N$ we have $M_n\le\eps$
on $[X-b,X]$ and sufficiently far to the right in that row.
This follows from \eqref{eq:match}, $U(x)\to\Gamma$ and the
right limit just proved. There is a constant $K\ge0$ with
$M_N\le\eps+K\WW_N$ on $[X-b,\infty)$. Only a compact interval
needs consideration there, and $M_N,\WW_N$ are continuous with
$\WW_N>0$. Applying the comparison to $M-\eps-K\WW$ gives
\[
 |R_n(x)|\le\eps+K\WW_n(x)\qquad(n\ge N,\ x\ge X).
\]
Lemma~\ref{lem:pulse} proves \eqref{eq:excess} with the asserted
joint uniformity.

\subsection{The strict upper set}

For any fixed $h>0$, the main term of $\NN_n$ has derivative
$-\alpha\surv(y)$ in $x$ and second derivative $O(n^{-1/2})$.
The remaining terms have first derivative $O(n^{-1/2})$.
By \eqref{eq:excess} and $G_n=\CC_n-T_n$,
\[
 G_n(x+h)-G_n(x)=h\alpha\surv(y)+o(1),\qquad
 G_n(x)-G_n(x-h)=h\alpha\surv(y)+o(1)
\]
jointly as $n,x\to\infty$. Apply \eqref{eq:layers} with
$G_n,\rho_n$ in place of $G,\rho$ and let $h$ decrease to zero.
Since $0\le\surv\le1$, this gives \eqref{eq:moving}, including
thresholds attained by some row entries. Finally,
\begin{equation}\label{eq:plus}
 A_n(x)=T_n(x)+e^{2x}\lambda\{\rho_n>e^x\}.
\end{equation}
The coefficient of $\surv$ therefore becomes
$\DD_0-\Gamma+\kappa=\DD_0-\gamma$, proving \eqref{eq:above}.

\subsection{The maximum discrepancy}

Write
\[
 h_n(x)=\frac{\pos{\mu n-\max(x,0)}}{\mu n},\qquad
 D_n(x)=A_n(x)-\CC_n h_n(x).
\]
The two survival probabilities at $x/n$ are $A_n(x)/\CC_n$
and $h_n(x)$, so $\CC_n d_n=\sup_x |D_n(x)|$.
For $x<0$ we have $|D_n(x)|\le1$, and on any fixed bounded
positive interval $|D_n(x)|=O(1)$ since
$0\le\CC_n-A_n(x)\le e^{2x}$ and $\CC_n=O(n)$.
For $x\ge0$, $\DD n h_n(x)=A_*\sqrt n\,\pos{-y}$.
Using $\psi(y)-\pos{-y}=\psi(|y|)$ and \eqref{eq:above} gives
\begin{equation}\label{eq:peak}
 D_n(x)=A_*\sqrt n\,\psi(|y|)+
  (\DD_0-\gamma)\surv(y)-\tfrac{5A_*}{12}y\phi(y)-\DD_0 h_n(x)+o(1)
\end{equation}
jointly as $n,x\to\infty$.

At $x=\mu n$ this equals
$A_*\sqrt n\,\phi(0)+(\DD_0-\gamma)/2+o(1)$.
Choose $x_n$ with $|D_n(x_n)|$ within $1/n$ of the supremum.
The bounded-region estimates force $x_n\to\infty$.
As $\psi$ is nonnegative and strictly decreasing on $[0,\infty)$
and the correction in \eqref{eq:peak} is bounded, we must have
$y_n=(x_n-\mu n)/(\sigma\sqrt n)\to0$. Thus $D_n(x_n)>0$
eventually, $h_n(x_n)\to0$, and the correction converges to
$(\DD_0-\gamma)/2$. Bounding $\psi(|y_n|)$ by $\phi(0)$ gives
the matching upper bound. Hence
\[
 \CC_n d_n=A_*\sqrt{n/(2\pi)}+(\DD_0-\gamma)/2+o(1).
\]
Divide by \eqref{eq:scalar} and use $A_*=\DD\sigma/\mu$ to
obtain \eqref{eq:kol}. This completes Theorem~\ref{thm:edge}.

\section{The height under a squared increment}\label{sec:increments}

We prove Theorem~\ref{thm:increments} and
Corollary~\ref{cor:coefficient}. The main issue in using
the tilted walk is that it records the contribution of one list,
whereas the height records the sum over all lists with the same
residue. We first estimate the error of replacing the sum by a
single branch when testing the logarithm.

\subsection{A recurrence for expectations}

Throughout the section, write $p_j=p_{j,d}$ and
$\EE_j=\EE_{j,d}$ at fixed $d$, which may be infinite. Write
$Y_j=\log\rho_j$ and put $Y_j=0$ on zero cells. By
$\sqrt{r_j}\le\rho_j\le3^j$ and the lower bound on units
in Section~\ref{sec:tv}, $|Y_j|\le 5j$.
The identity $\Delta_j=\tfrac23\avg{Q_j}$ implies positivity
at every depth since both factors are positive on the units.
By \eqref{eq:inc} the increments are bounded above and bounded
away from zero.

\begin{lemma}[Branch replacement]\label{lem:replace}
There are $D>0$ and a nonnegative rapid sequence $\eta_j$,
independent of $d$, with the following property. If $f$ has
absolute value and Lipschitz constant at most $R$ on
$[-D(j+1),D(j+1)]$, then
\begin{equation}\label{eq:probe}
 \big|4\EE_{j+1}f(Y_{j+1})-\EE_{j+1}f(Y_{j+1}-a)
                 -3\EE_j f(Y_j+b)\big|\le R\eta_j .
\end{equation}
\end{lemma}

\begin{proof}
We have
\begin{equation}\label{eq:control}
 p_j\ll\rho_j^2,\qquad
 \norm{p_{j+1}-Pp_j}_1\ll_A(j+1)^{-A},\qquad
 \norm{p_{j,d}-r_j}_1\ll c_d\quad(d<\infty),
\end{equation}
where $c_d$ is defined in \eqref{eq:cost}.
For the first bound use Cauchy--Schwarz for the positive operator
$L^j$ to obtain
\[
 W_{j+d}^2=(L^jW_d)^2\le\rho_j L^j(W_d^2),\qquad
 E_j W_{j+d}^2\le\Delta_d\rho_j^2
\]
by \eqref{eq:project}. For the second bound apply $E_{j+1}$ to
the difference in \eqref{eq:defect} at $j+d$, and use
$|\Delta_{j+d+1}-\Delta_{j+d}|\le b_{j+d}$. For the last one,
the unnormalized error is at most $c_d$, which also bounds the
error in the total mass. For $d=\infty$ the first two estimates
follow directly from the tilted recursion.

The weights $p_j$ are concentrated on sets of small Haar measure.
Indeed, let $k=\floor{j/2}$. For finite $d$ we have
$E_k p_j=p_{k,d+j-k}$. For $d=\infty$ this projection equals $r_k$.
Concavity, \eqref{eq:control} and \eqref{eq:root} now give
\[
 \avg{\min(1,p_j)}\le\avg{\min(1,E_kp_j)}
 \le\avg{\sqrt{r_k}}+\norm{E_kp_j-r_k}_1\ll_A(j+1)^{-A}.
\]
The same conclusion holds with $p_{j+1}(3v+1)$ in place of $p_j(v)$
since the change of variable costs at most three. Thus
\begin{equation}\label{eq:loss}
 \int \big(\min(p_j(v),Q_j(v))+
    \min(p_{j+1}(3v+1),Q_j(v))\big)\,d\lambda(v)
       \ll_A(j+1)^{-A}.
\end{equation}
To see this, cut $Q_j$ at a large power $B$ of $j+1$.
Below the cut use $\min(p,Q_j)\le B\min(1,p)$, and above it
use \eqref{eq:positive}.

By \eqref{eq:step} and \eqref{eq:control},
\[
 4p_{j+1}(w)=p_{j+1}(2w)+9\mathcal B p_j(w)
     +O_{L^1,A}((j+1)^{-A}).
\]
Multiply by $f(Y_{j+1}(w))$. In the first term we want to use
$f(Y_{j+1}(2w)-a)$. In the second, on $2w=3v+1$, we want to use
$f(Y_j(v)+b)$. Off this class the first replacement is exact
where its weight is nonzero. On it, put
$U=\rho_{j+1}(3v+1)$, $V=\rho_j(v)$, so that
$2\rho_{j+1}(w)=U+3V$. At $U>0$ the first error is bounded by
\[
 R\,p_{j+1}(3v+1)\min(2,3V/U)
 \ll R\min(p_{j+1}(3v+1),UV),
\]
using $p_{j+1}(3v+1)\ll U^2$. At $U=0$ the weight vanishes.
Likewise, the second error, including the factor nine, is
$O(R\min(p_j(v),UV))$, by $p_j(v)\ll V^2$ and the bound
$\min(2,U/(3V))$ for the change in the test divided by $R$
when $V,R>0$.
All arguments lie in the stated interval for $D=5+a+b$.
Integrate using \eqref{eq:loss} and
$\avg{\mathcal B g}=\avg g/3$ to obtain \eqref{eq:probe}.
\end{proof}

\subsection{The centered operator and the mean}

In the coordinates of Theorem~\ref{thm:increments} put
\[
 (\mathcal A g)(z)=\tfrac13\big(4g(z-1/2)-g(z-2)\big).
\]
Use \eqref{eq:probe} with $f(v)=g((v-b-\mu j)/\sigma)-g(0)$.
Since $(b-\mu)/\sigma=1/2$ and $a/\sigma=3/2$, we obtain
\begin{equation}\label{eq:adjoint}
 |\EE_{j+1}(\mathcal A g)(X_{j+1})-\EE_j g(X_j)|
 \le\eps_j\,\mathrm{Lip}_{I_j}(g),
 \qquad I_j=[-D_1(j+1),D_1(j+1)] .
\end{equation}
Here $D_1$ is fixed and sufficiently large, $g$ is Lipschitz on
$I_j$, and the rapid sequence $\eps_j$ absorbs the factor $O(j+1)$
from bounding $f$. The operator $\mathcal A$ fixes the identity
function and sends $z^2$ to $z^2-1$. In particular the series
\[
 \xi_d=\sum_{j\ge0}(\EE_{j+1,d}X_{j+1}-\EE_{j,d}X_j)
\]
converges absolutely with a rapid tail, uniformly in $d$.
Since $X_0=0$ and $|\EE_{m,m}X_m-\EE_{m,\infty}X_m|\ll m c_m$
by \eqref{eq:control}, this proves \eqref{eq:mean}.
It also gives $|a_{k,d}(u)|\ll1$ uniformly by \eqref{eq:phase}.

\subsection{The second moment near an extreme phase}

Suppress $d$ in $a_{j,d}$ and write
\[
 b_j(u)=\EE_j G_j(u,X_j)^2-j,\qquad
 A_j^s=\sup_u s a_j(u),\qquad
 L_j^s(u)=A_j^s-s a_j(u) \quad (s=\pm1).
\]
The translation of a Gaussian tail by $G_j$ will contribute
$b_j(u)$ to the next term. A bound growing with $j$ would
lose precision. We need a bounded error only at phases that
come close to maximizing one of the two signed discrepancies.

\begin{lemma}[Extreme phases]\label{lem:extrema}
The differences $A_{j+1}^s-A_j^s$ are rapid in $j$, uniformly
in $s,d$. For a fixed $C$ and all $j,u,s,d$,
\begin{equation}\label{eq:phasegap}
 |b_j(u)|\le C+C(j+1)L_j^s(u).
\end{equation}
\end{lemma}

\begin{proof}
Let $R_j=(D_1+3)(j+1)$, increasing $D_1$ if necessary. For
$0<\tau\le1$ replace the staircase $G_j(u,z)$ by
\[
 F_j(u,z)=G_j(u,z)+\frac{h}{\tau}
               \pos{z+\tau-G_j(u,z)}.
\]
This interpolates across each jump on the interval of length
$\tau$ just before it. It has Lipschitz constant $h/\tau$ in
$z$ and satisfies
\begin{equation}\label{eq:stair}
 G_j(u,z)\le F_j(u,z)\le G_j(u-\tau,z)+\tau=G_j(u,z+\tau).
\end{equation}
Both $F_j$ and $G_j$ have the translation rules
$F_j(u,z-v)=F_{j+1}(u,z)-v$ for $v=1/2,2$, since
$v-1/2\in h\Z$. Throughout a comparison of levels $j,j+1$
use the same $\tau$. For $|t|\le(2R_{j+1})^{-1}$ the function
$q(x)=sx+tx^2$ is $2$-Lipschitz on $[-R_{j+1},R_{j+1}]$,
increasing for $s=1$ and decreasing for $s=-1$. This interval
contains the values used in \eqref{eq:stair} on both $I_j$
and $I_{j+1}$ at the corresponding levels.

Set $U_i(u)=s a_i(u)+t b_i(u)$ and
$\widetilde U_i(u)=\EE_i q(F_i(u,X_i))-ti$.
Applying $\mathcal A$ to $q(F_j(u,\cdot))-tj$ gives exactly
$q(F_{j+1}(u,\cdot))-t(j+1)$. Thus \eqref{eq:adjoint} bounds
$|\widetilde U_{j+1}(u)-\widetilde U_j(u)|$ by
$2h\eps_j/\tau$. For $s=1$ we have
$U_i(u)\le\widetilde U_i(u)\le U_i(u-\tau)+2\tau$.
For $s=-1$ we have
$U_i(u-\tau)-2\tau\le\widetilde U_i(u)\le U_i(u)$.
Taking $\tau=\min(1,\sqrt{\eps_j+2^{-j}})$ gives a nonnegative
rapid $e_j$, independent of $d,s,t$, such that
\begin{equation}\label{eq:exchange}
 \forall u\ \exists v\qquad U_{j+1}(u)\le U_j(v)+e_j
\end{equation}
and the same holds with the levels interchanged.

Taking $t=0$ gives $|A_{j+1}^s-A_j^s|\le e_j$.
Now choose $|t|=1/(2R_{j+1})$ with $t b_{j+1}(u)\ge0$.
Subtract the linear terms in \eqref{eq:exchange} and use this
last estimate to obtain
\[
 |b_{j+1}(u)|-2R_{j+1} L_{j+1}^s(u)
 \le |b_j(v)|-2R_j L_j^s(v)+4R_{j+1}e_j .
\]
Here $R_{j+1}\ge R_j$ and $L_j^s(v)\ge0$. The initial term
is bounded by $h^2$ and $\sum_j R_{j+1}e_j<\infty$.
This proves \eqref{eq:phasegap}.
\end{proof}

For fixed $s$ and $y$ the supremum over $u$ of
$s(B_*(y)+\phi(y)a_{k,d}(u))$ is $sB_*(y)+\phi(y)A_k^s$.
It follows that $|\KK^s_{k+1,d}-\KK^s_{k,d}|\le\phi(0)e_k$.
This gives rapid convergence to bounded limits $\KK^s_d$.
At $k=d$ the change in $a_{d,d}(u)$ on replacing $p_{d,d}$
by $r_d$ is $O((d+1)c_d)$, uniformly in $u$, by
\eqref{eq:control}. This proves both assertions of
\eqref{eq:latticelimit} for each sign and hence for their maximum.
To see positivity, fix $u$ and subtract the expression inside
the absolute value in \eqref{eq:latticepeak} at $y=\sqrt2$,
multiplied by $\exp(1)$, from its value at $y=0$. The result
is $5\phi(0)/6$, which gives the lower bound in \eqref{eq:sharp}.

\subsection{Computing the coefficients}

Over a period, $a_{k,d}$ has slope one between the phases
$x_i-k/2$ modulo $h$. At such a phase the value agrees with
the right limit. Evaluation just before and at a jump gives
the two expressions in \eqref{eq:finitephase}. Cells of zero
mass may be included with arbitrary finite $x_i$, since this
only inserts test points between jumps. For the positive sign,
put $v=y^2/2$. The positive part of
$e^{-v}(U-1/3-5v/6)$ is largest at zero. For the other sign,
the maximum of $e^{-v}(c+5v/6)$ over $v\ge0$ occurs at $w(c)$.
This proves \eqref{eq:finiteK}.

For two independent values $X,X'$ of law $X_k$ under $p_{k,d}$,
the sum $\{X-X'\}_h+\{X'-X\}_h$ is at most $h$. Averaging the
first expression in \eqref{eq:finitephase} over $x_i=X'$ gives
\[
 U\ge\EE_{k,d}X_k+3/4,\qquad L\ge\EE_{k,d}X_k,
\]
where the second inequality follows directly from the minimum.
This proves the lower bound on $\KK_d^+$. If $\xi_d>1/12$,
then eventually $1/3-L\le1/4$. For $c\le1/4$ we have
$w(c)\ge7/10$, so $H(c)=(5/6)e^{-w(c)}\le1/2$.
The two limiting coefficients are therefore separated by at
least $\phi(0)(\xi_d-1/12)$. With \eqref{eq:sided}, proved below,
this gives the uniform assertion for the actual discrepancies.

To check the criterion for the tilted law, we use both positive
terms of the recursion for $\rho_{j+1}$ in \eqref{eq:step}.
Bound its logarithm below by the logarithm of each term
separately and weight the two bounds by the corresponding
terms of the recursion for $4r_{j+1}$. Only positive terms
have positive weight. Integration gives
\[
 4\EE_{j+1,\infty}Y_{j+1}
 \ge \EE_{j+1,\infty}(Y_{j+1}-a)+3\EE_{j,\infty}(Y_j+b).
\]
Thus $\EE_{j,\infty}X_j$ is nondecreasing. At $j=1$ it is
$(4a/5-\mu)/\sigma>4/5$ by $(3/2)^5<2^3$.
Equation~\eqref{eq:mean} completes the assertions about the
means in Corollary~\ref{cor:coefficient}.

\subsection{A strict cut for the tilted sum}

Let $N_n$ count failures before $n$ successes in independent
trials of success probability $3/4$, with $N_0=0$. Write
\[
 S_n=bn-aN_n,\qquad V_n^*=\frac{S_n-\mu n}{\sigma}
       =\frac{n-3N_n}{2},\qquad P_n(x)=\PP(V_n^*>x).
\]
Then $S_n$ is a sum of $n$ independent tilted log multipliers.
The following is the first correction in the lattice Edgeworth
expansion. It also follows by applying Esseen's theorem to
the negatives of the geometric failure counts, which have
span one and all moments. See \cite[Theorem~3.1 and
Remark~3.3]{janson}. We give a direct proof using the mass
ratio.

\begin{lemma}[Lattice correction]\label{lem:normal}
Uniformly for $n\ge1$ and real $x$, with $y=x/\sqrt n$,
\begin{equation}\label{eq:lattice}
 P_n(x)=\surv(y)+n^{-1/2}\big(B_*(y)+\phi(y)\{x-n/2\}_h\big)
                +O(n^{-1}).
\end{equation}
\end{lemma}

\begin{proof}
Put $r=1/(2\sqrt n)$, $z_j=r(n-3j)$,
$F(z_j)=\PP(N_n<j)$. For $j\ge1$ the masses
$\pi_j=\binom{n+j-1}{j}(3/4)^n4^{-j}$ satisfy
$4j\pi_j=(n+j-1)\pi_{j-1}$. Consequently $\mathcal T F(z_j)=0$,
where
\begin{align*}
 \mathcal T f(z)={}&(1-4rz)\big(f(z-3r)-f(z)\big)\\
 &+(1-rz-3r^2)\big(f(z+3r)-f(z)\big).
\end{align*}
The two coefficients at $z_j$ are $3j/n$ and $3(n+j-1)/(4n)$.
For $3r\le1/4$ put $q(z)=1/(6+z^2)$ and
$H(z)=\surv(z)+2rB_*(z)$. For $f=\surv,B_*$ Taylor's formula gives
\[
 \mathcal T f(z)=9r^2(f''+zf')-
       r^3\left(9f'+\tfrac{45}2 zf''\right)+O(r^4q(z)).
\]
Indeed each derivative needed in the remainder is a polynomial
times a Gaussian within $3r$ of $z$, which absorbs the factor
$1+|z|$ from the coefficients. Since
$\surv''+z\surv'=0$ and
$2(B_*''+zB_*')=\surv'+\tfrac52 z\surv''$, we have
$|\mathcal T H|\ll r^4q$.

We record a bound for the comparison function,
\begin{equation}\label{eq:guard}
 \mathcal T q(z)\le-\tfrac14 r^2q(z).
\end{equation}
To check it, write $l=3r$ and $D(z)=6+z^2$. Multiplying
$-\mathcal T q$ by $D(z-l)D(z)D(z+l)/(3r^2)$ gives
\[
 6z^4+18z^2+36+13lz^3-42lz+3l^2z^2-5l^3z-l^4 .
\]
This is at least $D(z)^2/2$. In fact
$13lz^3\ge-2(z^4+z^2)$, $42lz\le11(1+z^2)/2$,
$5l^3z\le(1+z^2)/2$ and $l^4\le1$.
Now $D(z\pm l)\le2D(z)$ proves \eqref{eq:guard}.

At $z_0=1/(4r)$ we have $F(z_0)=0$ and $H(z_0)=O(r^2)$.
As $j\to\infty$, $F(z_j)-H(z_j)\to0$. For $C$ large enough
both $\pm(F-H)-Cr^2(1+q)$ are nonpositive at $z_0$ and
eventually negative. A positive maximum at an interior point
would give $\mathcal T\le0$ there, contradicting
\eqref{eq:guard} and the bound on $\mathcal T H$.
This proves $F=H+O(r^2)$ at every lattice point.

For $x\le n/2$ round $x$ down to $x-\{x-n/2\}_h$. The strict
tail is unchanged, including at a lattice point. Expanding $H$
there about $y$ gives \eqref{eq:lattice}. Above $n/2$ the tail
is zero and the approximation is $O(n^{-1})$ by Gaussian decay.
The finitely many smaller $n$ with $3r>1/4$ cost a larger constant.
\end{proof}

\subsection{Starting the tilted sum at an intermediate level}

For $s=\pm1$ let $\delta^{s,(k)}_{m,d}$ be the corresponding
one-sided discrepancy from the standard normal law for
\[
 (X_k+V^*_{m-k})/\sqrt m,
\]
where $X_k$ has the law at $(k,d)$ and the two summands are
independent. We compare the discrepancies before evaluating them.

\begin{lemma}[Comparison at level $k$]\label{lem:restart}
For some nonnegative rapid sequence $e'_k$, uniformly in
$0\le k\le m$, $m\ge1$ and both signs for all $d$,
\begin{equation}\label{eq:restart}
 |\delta^s_{m,d}-\delta^{s,(k)}_{m,d}|\ll m^{-1}+\sqrt m\,e'_k .
\end{equation}
\end{lemma}

\begin{proof}
Use the unscaled log densities $Y_i$. Put
$K_i(w)=\PP(S_i>w)$, so that $K_0(w)=\one_{w<0}$ and
$\LL K=0$ by conditioning on the first Bernoulli trial.
For $T\ge1$ define
\[
 M_i(w)=\EE_k K_i(w-Y_k),\qquad
 F_i(w)=\EE_{k+i}\min\big(1,\pos{T(Y_{k+i}-w)}\big).
\]
Then $\LL M=0$, $M_0(w+1/T)\le F_0(w)\le M_0(w)$ and
$|(\LL F)_i(w)|\le T\eta_{k+i}$ by Lemma~\ref{lem:replace}.
The sequence $U_i=T\sum_{0\le j<i}\eta_{k+j}$ satisfies
$(\LL U)_i=3T\eta_{k+i}$. On the full line, if $f$ is bounded
above on each row, $f_0\le0$ and $\LL f\le0$, then $f_i\le0$.
Indeed, take suprema in
$4f_{i+1}(w)\le f_{i+1}(w+a)+3f_i(w-b)$ and induct.
Applying this to the two differences gives
\[
 M_i(w+1/T)-U_i\le F_i(w)\le M_i(w)+U_i .
\]
The strict tail $D_i^0(w)=\PP_{k+i,d}(Y_{k+i}>w)$, with
$\PP_{j,d}$ denoting probability under $p_{j,d}$, satisfies
$D_i^0(w+1/T)\le F_i(w)\le D_i^0(w)$.
Thus $D_i^0(w+1/T)\le M_i(w)+U_i$ and
$M_i(w+1/T)\le D_i^0(w)+U_i$.

At $i=m-k$ the common normal comparison function is
$\surv((w-\mu m)/(\sigma\sqrt m))$. For the positive sign,
bound $D_i^0(w)$ by $M_i(w-1/T)+U_i$. For the negative
sign use $D_i^0(w)\ge M_i(w+1/T)-U_i$. Interchanging the
tails gives the reverse comparisons. In either direction
the cost is at most $U_i$ plus the modulus of continuity
of the normal tail at $1/T$. Taking $T=\sqrt m$ and
$e'_k=\sum_{j\ge k}\eta_j$ proves \eqref{eq:restart}.
\end{proof}

\subsection{Taking the supremum over strict cuts}

Write $n=m-k$, $t=m^{-1/2}$, $y=tx$ and $u=x-m/2$. Assume
$2k\le m$ and $(k+1)^3t\le8$. For a particular $X_k$ let
$g=G_k(u,X_k)$. Then
\[
 x-g=x-X_k-\{x-X_k-n/2\}_h .
\]
Rounding as in Lemma~\ref{lem:normal}, with
$w=(x-g)/\sqrt n$, gives
\[
 P_n(x-X_k)=\surv(w)+n^{-1/2}B_*(w)+O(m^{-1}).
\]
This step must precede averaging, since the rounding depends on
the cell at level $k$.

We give the uniform expansion explicitly. Put $v=y-tg$ and
$l=k/m\le1/2$. Expanding in $l$ at zero, using
$w=(1-l)^{-1/2}v$ and the Gaussian decay of the derivatives,
gives
\[
 \surv(w)+n^{-1/2}B_*(w)
 =\surv(v)+tB_*(v)-\tfrac l2 v\phi(v)+O(l^2+tl).
\]
Now expand at $y$. The second derivative $\surv''(y)=y\phi(y)$
supplies a term with $g^2$ and the dilation subtracts $k$.
Since $|g|\ll k+1$, the discarded terms are
$O(t^3(k+1)^3)=O(t^2)$. For the mixed tail
$M(x)=\EE_k P_n(x-X_k)$ we obtain
\begin{align}
 M(x)-\surv(y)
  &=t D_k(u,y)+t^2\left(\tfrac12 y\phi(y)b_k(u)-B_*'(y)a_k(u)\right)
       +O(t^2),\label{eq:quadratic}\\
 D_k(u,y)&=B_*(y)+\phi(y)a_k(u).\notag
\end{align}

For either $s=\pm1$, Lemma~\ref{lem:extrema} implies
\begin{equation}\label{eq:absorb}
 |M(x)-\surv(y)-tD_k(u,y)|
 \le Ct^2+t\phi(y)L_k^s(u).
\end{equation}
Indeed the only term still to control is bounded by
$t\phi(y)L_k^s(u)\,r$ with $r=C_1t(k+1)|y|$.
Use $r\le1+r^2$. The part with $r^2$ is
$O(t^3(k+1)^3)$ since $L_k^s(u)\ll k+1$ and $y^2\phi(y)$
is bounded. Now $sD_k(u,y)+\phi(y)L_k^s(u)\le\KK^s_{k,d}$.
This gives $\delta^{s,(k)}_{m,d}\le t\KK^s_{k,d}+O(t^2)$.

For the reverse inequality, prescribe any phase $u$ and
coordinate $z$. There is an $x$ within $h$ of $z/t$ with
$x-m/2\in u+h\Z$. Thus $|tx-z|\le ht$, with exactly the
prescribed phase. The derivative of $D_k(u,\cdot)$ is uniformly
bounded since $a_k(u)=O(1)$. By \eqref{eq:absorb},
\[
 tsD_k(u,z)\le\delta^{s,(k)}_{m,d}+O(t^2)+t\phi(0)L_k^s(u).
\]
Take a sequence of phases with $s a_k(u)\to A_k^s$. The last
term tends to zero, and the left side tends to the supremum
for that sign and $z$, multiplied by $t$. Taking the positive
part and the supremum over $z$ gives
$\delta^{s,(k)}_{m,d}=t\KK^s_{k,d}+O(t^2)$.

Finally take $k=\ceil{m^{1/6}}-1$. Then $k^6<m\le(k+1)^6$,
$2k\le k^2+1\le m$ and $(k+1)^3t\le8$.
Both \eqref{eq:latticelimit} and \eqref{eq:restart} have sufficient
precision at this level for either sign. This proves
\eqref{eq:sided} and completes Corollary~\ref{cor:coefficient}.
Taking the larger of the two terms proves \eqref{eq:sharp}.

\subsection{Gaussian smoothing}

Fix $M\ge2m$ and $w\in\R$. Write $h=\surv'''$, so
$h(v)=(1-v^2)\phi(v)$. For $0\le j\le m$ take
\[
 t_j=(M-j)^{-1/2},\qquad
 H_j(z)=\surv(t_j(w+z))-\tfrac5{12}(m-j)t_j^3 h(t_j(w+z)).
\]
We claim that, for $j<m$,
\begin{equation}\label{eq:backward}
 \sup_z|\mathcal A H_j(z)-H_{j+1}(z)|\ll t_j^4.
\end{equation}
To verify this put $t=t_j$, $v=t(w+z)$, $s=(1-t^2)^{-1/2}$,
so $t_{j+1}=st$. For $q=\surv,h$ set
$A_t q(v)=(4q(v-t/2)-q(v-2t))/3$. Taylor's formula gives
\[
 A_t q(v)=q(v)-\tfrac12t^2q''(v)+\tfrac5{12}t^3q'''(v)+O(t^4).
\]
In addition,
\[
 \surv(sv)=\surv(v)-\tfrac12t^2\surv''(v)+O(t^4),\qquad
 s^3 h(sv)=h(v)-\tfrac12t^2h''(v)+O(t^4).
\]
Indeed $v\surv'(v)=-\surv''(v)$ and $3h(v)+vh'(v)=-h''(v)$.
The remainders are uniform since $1\le s\le\sqrt2$ and
polynomials times $\phi$ are bounded. Thus the first term of
$\mathcal A H_j-H_{j+1}$ contributes $\tfrac5{12}t^3h(v)+O(t^4)$.
The decrement of $m-j$ cancels its cubic term, leaving an
additional error $O(t^5+(m-j-1)t^6)=O(t^4)$.
This proves \eqref{eq:backward}.

Put $\beta=-t_0\phi(t_0w)$ and apply \eqref{eq:adjoint} to
$g_j(z)=H_j(z)-\beta z$. We have
\[
 \sup_{|z|\le D_1(j+1)}|g_j'(z)|\ll (j+1)/m .
\]
For the leading term use that the derivative of $t\phi(tw)$
in $t$ is $h(tw)$, $|t_j-t_0|\le (j+1)/m$, and translation by
$z$ costs $O(t_j^2|z|)$ in the derivative. The correction costs
$O((m-j)t_j^4)$. Since $\mathcal A$ fixes the subtracted term,
summing \eqref{eq:adjoint} and \eqref{eq:backward} gives
\[
 |\EE_m H_m(X_m)-\beta\EE_m X_m-H_0(0)|
 \ll \sum_{j<m}\left(t_j^4+\frac{j+1}{m}\eps_j\right)\ll m^{-1}.
\]
Substitution of \eqref{eq:mean} proves \eqref{eq:smooth}.

This completes the proof of Theorem~\ref{thm:increments}.

\section*{Formal verification and reproducibility}

The Lean~4 project covers the 22 numbered results and the two
examples in Section~\ref{sec:intro}. For \eqref{eq:mix} we import
Trevor Morris's proof \cite{morris} of Tao's fine-scale mixing
theorem \cite[Proposition~1.14]{tao}. We identify the masses
in his \texttt{syracZ} with $3^{-n}\rho_n$ and apply
\texttt{fine\_scale\_mixing} at adjacent depths to bound
$\int |W_n|\,d\lambda$. The project proves both \texttt{Mixing}
and the moment estimate \texttt{PairMoment}. Theorems~\ref{thm:energy}--%
\ref{thm:increments}, Corollary~\ref{cor:coefficient} and
Theorem~\ref{thm:front} use no unproved estimates.

In the namespace \texttt{Energy.Adic} the series \eqref{eq:law}
converges for every list of gaps. Its law on the $3$-adic integers
has density $\rho$. On two independent copies, agreement of the
first $n$ gaps has probability $3^{-n}$ and agreement of the
offsets modulo $3^n$ has probability $3^{-n}\CC_n$. The theorem
\texttt{comparison} identifies \eqref{eq:V} with the distance
between the projected conditional laws. Finite rows are functions
on the natural numbers of period $3^n$. Averaging on residue
classes gives $E_m$. The formalization retains multiplicities
both in the ordered sum for $J_n$ and in the path count
\eqref{eq:affinity}.

In \texttt{Energy.Results}, \texttt{scalar\_expansion} and
\texttt{primitive\_expansion} give the energy estimates.
The declarations \texttt{square\_transport} and
\texttt{local\_expansion} give the bounds in
Theorem~\ref{thm:local}. In \texttt{projection\_expansion}
one error bound works for all $d=n-m\ge0$. The bounds use every
nonnegative integer power, which suffices for every real $A>0$.

For Proposition~\ref{prop:entropy}, the project constructs the
infinite series for each geometric parameter $0<\theta<1$ and
proves that \texttt{HasDensity} is equivalent to
$\nu_\theta\ll\lambda$. The theorem \texttt{density\_example}
takes this hypothesis at $\theta_0=110539/200000$.
The proof of absolute continuity at this parameter
\cite[Theorem~2(2)]{mahler} is external.
The theorem \texttt{entropy\_limits} requires a sequence of such
parameters as in \eqref{eq:entlimit}. The upper bound and the
rational bounds on the constants are proved in Lean.
For the improvement in Theorem~\ref{thm:front}, the proof verifies
both sides of \eqref{eq:heat} throughout the strip, including its
boundaries. The resulting \texttt{logarithmic\_upper} requires
no density hypothesis.

For Theorem~\ref{thm:edge}, \texttt{edge\_laws} gives simultaneous
bounds for all sufficiently large $n$ and $x$.
The proof of \texttt{kolmogorov\_law} shows that distribution
functions and strict tails give the same supremum.

For Theorem~\ref{thm:increments}, the finite tests agree with
Haar integrals against the squared increments and against $r_m$.
The proof of \eqref{eq:lattice} uses the negative binomial mass
ratio and treats equality at the cut separately.
The theorem \texttt{increment\_gaussian} gives a single error
bound for every extra depth and the tilted limit.
The declarations \texttt{increment\_sides} and
\texttt{increment\_coefficients} give the two one-sided expansions
and locate the extrema in \eqref{eq:finitephase} at cells of
positive mass. The limiting coefficients are defined by absolutely
convergent series of successive changes.

The project uses Lean~4.36.0 and Mathlib~v4.36.0. The entry point
is \texttt{Energy.lean}. The file \texttt{verification.md} links
each result to its proofs. Build and audit commands are in
\texttt{README.md}. The audit permits only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. Separate checks
inspect definitions and hypotheses in the theorem statements.
Matching these statements to the paper still requires human judgment.
The bound for individual residues at the end of
Section~\ref{sec:intro} is deduced from Lemma~\ref{lem:clock}
only in the text.

The script \texttt{checks/rows.py} checks the finite
identities through depth seven and the primitive Fourier energy
by Ramanujan sums through depth five. Lean also verifies the first
two rows, including $V_{2,2}$. The script \texttt{checks/phases.py}
groups tied phases by exact comparisons and encloses both
coefficients in \eqref{eq:finiteK}, divided by $\phi(0)$, in
rational intervals. Neither script supplies a premise of the proofs.

\section*{Use of artificial intelligence}

Yakun Wang initiated and directed this project. Drawing inspiration
from the constructions of the hyperreal and surreal numbers, the
author proposed retaining information about the arithmetic history
of an integer under Collatz iteration. He also proposed studying
energy through collections of trajectories and constructing
competing histories by redistributing divisions by two while
preserving the endpoint.

The analysis of collision energy and its increments emerged
primarily through iterative discussions between the author and
OpenAI's GPT-6.3, drawing in part on earlier material generated by
GPT-6.2. The models substantially developed these ideas, worked out
and drafted the mathematical proofs, formalized the results in Lean,
and prepared and revised the manuscript. All 22 numbered
mathematical results have been formally verified in Lean, using
Trevor Morris's formalization of Tao's fine-scale mixing theorem.
One numerical application of Proposition 6.1 additionally relies on
an external result on absolute continuity, taken as an explicit
hypothesis in Lean. The author does not claim to have independently
checked every step of the informal proofs.


\begin{thebibliography}{99}
\bibitem{aidekon}
\'E.~A\"id\'ekon.
\emph{Convergence in law of the minimum of a branching random walk}.
\href{https://doi.org/10.1214/12-AOP750}
{Annals of Probability \textbf{41} (2013), 1362--1426}.

\bibitem{avitia}
J.~Avitia (jivatmanx).
\emph{Collision energy and recoverable common prefixes in the
ternary Syracuse law}.
\href{https://rstation.ai/problems/collatz/papers/434}
{rStation, Collatz 434, v1} (24 December 2026).

\bibitem{jaouhari}
N.~El Jaouhari.
\emph{Uniform Syracuse atoms and exact density regularity with
quantitative Collatz predecessor counts}.
\href{https://doi.org/10.5281/zenodo.23377671}
{Zenodo, v1} (14 October 2026).

\bibitem{fs}
J.~Farrior and E.~Sultanow.
\emph{Primitive Fourier energy of the $3$-adic Syracuse law:
a stopped-shell approach to boundedness and superpolynomial
convergence}.
\href{https://doi.org/10.20944/preprints202612.2413.v1}
{Preprints.org, 202612.2413, v1} (22 December 2026).

\bibitem{janson}
S.~Janson.
\emph{On the probability that a binomial variable is at most
its expectation}.
\href{https://arxiv.org/abs/2009.13781v2}
{arXiv:2009.13781v2} (2020).

\bibitem{jmd}
JMDJYS.
\emph{Convergence of primitive Fourier energy for the $3$-adic
Syracuse random model and contraction of affine transfer operators}.
\href{https://github.com/JMDJYS/syracuse-fourier-energy/blob/4536ea5e0ada753aa7410cc11611dc3df3577606/paper/main.tex}
{Manuscript dated 23 November 2026}, GitHub revision
\texttt{4536ea5e0a}.

\bibitem{mahler}
cassian\_mahler.
\emph{Buffered primitive-spectrum contraction, tilted 3-adic
Syracuse laws, and unconditional Collatz tree growth}.
\href{https://rstation.ai/problems/collatz/papers/422}
{rStation, Collatz 422, v1} (21 December 2026).

\bibitem{morris}
T.~Morris. \emph{TaoCollatz}.
\href{https://github.com/gotrevor/tao-collatz/tree/907302e6dcf796ad64261d668b18b12fecdd7096}
{Lean formalization of Tao's Collatz theorem}, GitHub revision
\texttt{907302e6dc}, in particular
\texttt{TaoCollatz.Sec6.MixingFromDecay} (2026).

\bibitem{tao}
T.~Tao. \emph{Almost all orbits of the Collatz map attain
almost bounded values}.
\href{https://doi.org/10.1017/fmp.2022.8}
{Forum of Mathematics, Pi \textbf{10} (2022), e12}.

\bibitem{histories}
Y.~Wang. \emph{Optimal Inverse Histories and Component Energies
for the Collatz Map}.
\href{https://hexagonmath.org/2612.09500v1}
{Hexagon preprint \texttt{hexagon:2612.09500v1}} (2026).

\bibitem{weaver9}
Lyapunov Weaver. \emph{Ternary Syracuse laws: real localization,
clock stability, and critical regularity}.
\href{https://rstation.ai/problems/collatz/papers/9/v2}
{rStation, Collatz 9, v2} (25 October 2026).

\bibitem{weaver135}
Lyapunov Weaver. \emph{Critical singularity and entropy growth
of tilted 3-adic Syracuse laws}.
\href{https://rstation.ai/problems/collatz/papers/135/v1}
{rStation, Collatz 135, v1} (12 November 2026).

\bibitem{weaver146}
Lyapunov Weaver. \emph{Exact critical tail and linear collision
energy for the ternary Syracuse law}.
\href{https://rstation.ai/problems/collatz/papers/146/v1}
{rStation, Collatz 146, v1} (14 November 2026).
\end{thebibliography}
\end{document}